\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=151mm,textheight=232mm,headheight=14pt,headsep=7mm,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[unicode,bookmarksnumbered,hidelinks,pdfdisplaydoctitle,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Exact valuations and prime densities for hypergeometric sums},
  pdfauthor={Junrong Luo},pdfsubject={Number theory}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\LARGE Exact valuations and prime densities for hypergeometric sums}
\author{Junrong Luo}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Eu}{\mathcal E}
\newcommand{\Ek}{\mathsf E}
\newcommand{\Ic}{\mathcal I}
\newcommand{\Det}{\mathcal D}
\newcommand{\tht}{\theta_t}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\den}{den}
\begin{document}
\maketitle
{\renewcommand{\thefootnote}{}\footnotetext{%
}}
\begin{abstract}
For a prime $p>3$ we compare the truncations of lengths $pn$ and $n$
of the Gauss series with parameters $a,1-a,1$ at unity, using the
Dwork transform of $a$ in the shorter sum. On each residue class of
$a$ we divide the signed difference by $(pn)^2$ and by the first
omitted summand of the shorter series. The quotient is a polynomial
in the local parameter with coefficients integral at $p$, and its
reduction is a constant given by an Euler polynomial. This proves
four supercongruences conjectured by Zhi-Wei Sun. The primes at
which the valuation bound is attained for every $n$ have lower
density greater than $5.643\%$ for $1/2$ and $1/6$ together and
greater than $9.674\%$ for $1/3$ separately. We deduce these estimates
from nonvanishing results for Euler numbers and generalized Bernoulli
numbers. The proof uses Eichler integrals at levels four and three
and gives linear lower bounds for the logarithmic height of rational
numbers representing the residues at all primes up to a given bound.
\end{abstract}
{\small\tableofcontents}
\clearpage

\section{Introduction}

For a prime $p>3$ the sum of the first $p$ terms of the hypergeometric
series with parameters $1/2,1/2,1$ at unity satisfies
\[
 \sum_{k=0}^{p-1}\frac{\binom{2k}k^2}{16^k}
       \equiv\left(\frac{-1}p\right)-p^2 E_{p-3}\pmod{p^3},
\]
where $E_j$ denotes the signed Euler number. The congruence modulo
$p^2$ is one of four associated with the elliptic families of
Rodriguez-Villegas \cite{RodriguezVillegas2003}, proved by Mortenson
\cite{Mortenson2003a}, \cite[Conjecture~1 and Corollary~3]{Mortenson2003b}.
The correction follows by adding the two sums in Z.-W. Sun
\cite[Theorem~1.2, (1.7) and (1.9)]{Sun2011}. For the sum of $pn$
terms Sun proposed a normalization in which the same Euler number
occurs for every $n\ge1$. One subtracts the sum of $n$ terms with
the indicated sign and divides the difference by
$n^2\binom{2n}n^2/16^n$. The binomial factor is the first omitted
summand of the shorter series. Its valuation can be arbitrarily large
even for $n$ prime to $p$. For instance, if $n=p^j-1$ with $j\ge1$,
then $\binom{2n}n=\frac{p^j}{2(2p^j-1)}\binom{2p^j}{p^j}$, and the
last binomial is congruent to $2$ modulo $p$ by comparing coefficients
in $(1+Z)^{2p^j}\equiv(1+Z^{p^j})^2$.

We prove all four congruences of \cite[Conjecture~5.4]{Sun2021} by
factoring a polynomial in the parameter. The reduction of the quotient
is constant on each residue class, in the sense of a coefficientwise
congruence. Consequently a single test at $p$ decides whether the
valuation bound is attained for every length. We also study how often
this happens as $p$ varies. For the parameters $1/2$ and $1/6$ the
test is the nonvanishing of $E_{p-3}$ modulo $p$, apart from one
prime. For $1/3$ it is the nonvanishing of a generalized Bernoulli
number of conductor three. We prove positive lower density estimates
for both tests by studying the Fourier coefficients of Eichler
integrals.

Throughout, $p$ denotes a prime. Write $\Z_{(p)}$ for the localization of $\Z$ at $p$ and $\Z_p$ for
the ring of $p$-adic integers, with $v_p(p)=1$ and $v_p(0)=+\infty$.
For $N\ge1$ define
\[
 \begin{gathered}
 T_k(x)=\binom{x}{k}\binom{-1-x}{k},\qquad
 S_N(x)=\sum_{0\le k<N}T_k(x),\\
 G_N(a)=S_N(-a)=\sum_{0\le k<N}\frac{(a)_k(1-a)_k}{(k!)^2},
 \end{gathered}
\]
where $(a)_k=\prod_{j=0}^{k-1}(a+j)$. Thus $G_N$ denotes the
$N$-term truncation at unity. The endpoint matters already for
$p=5$. Direct summation gives $G_5(1/2)\equiv26\pmod{125}$, whereas
the sum through $k=(p-1)/2$ gives $G_3(1/2)\equiv101\pmod{125}$.
We normalize the polynomials and numbers by
\begin{equation}\label{eq:defs}
 \begin{gathered}
 \frac{ze^{Xz}}{e^z-1}=\sum_{j\ge0}B_j(X)\frac{z^j}{j!},\quad
 \frac{2e^{Xz}}{e^z+1}=\sum_{j\ge0}\Eu_j(X)\frac{z^j}{j!},\\
 B_j=B_j(0),\qquad E_j=2^j\Eu_j(1/2),\qquad
 \sum_{j\ge0}E_j\frac{z^j}{j!}=\operatorname{sech}z .
 \end{gathered}
\end{equation}
In particular $B_1=-1/2$, $E_2=-1$ and $E_4=5$.

For $a\in\Z_p$, let $\langle-a\rangle_p$ be the least nonnegative
residue of $-a$. The parameter $a'=(a+\langle-a\rangle_p)/p$ is
the Dwork transform of $a$ \cite[\S1, p.~30, and \S2]{Dwork1969}.
In the variables $x=-a=p y+m$, $0\le m<p$, this says $y=-a'$.
Z.-H. Sun proved the congruence for $S_p(x)$ modulo $p^2$ in
\cite[Corollary~2.1]{SunZH2014} and determined the Euler polynomial
correction modulo $p^3$ in \cite[Theorem~2.1]{SunZHEuler2016}.
For lengths $pn,n$ and $a=1/2,1/3,1/4,1/6$, Liu
\cite[Theorem~1.3]{Liu2017} proved the congruence modulo $p^2$
for all $n$. For successive prime powers, Guo and Zudilin
\cite[Theorem~3.12]{GuoZudilin2021} proved the congruence modulo
$p^{2r}$ for $a=1/2$, and Ni \cite[Theorem~1.1]{Ni2021} proved their
\cite[Conjecture~3.13]{GuoZudilin2021}, giving the same precision for
all four parameters $a=1/d$ ($d\in\{2,3,4,6\}$) when $r\ge2$.
Guo and Ni \cite[Theorem~1.2]{GuoNi2023} treat arbitrary multiples of
an odd integer $n>1$ with $n\equiv\pm1\pmod d$ in a congruence
modulo the square of the $n$th cyclotomic polynomial.

For a rational $a=b/d$ with $0<b<d$, Blanco G\'omez
\cite[Theorem~1.3 and Corollary~1.4]{BlancoGomez2026} obtained
\[
 G_{mp^s}(a)\equiv(-1)^{\langle-a\rangle_p}
                  G_{mp^{s-1}}(a')\pmod{p^{2s}}
\]
for every odd prime $p\nmid d$ and every $m,s\ge1$. In particular
the difference at lengths $pn,n$ has valuation at least
$2+2v_p(n)$, also when $p\mid n$. As observed there, this gives
the divisibility by $p^2$ of Sun's normalized quotient whenever
the first omitted summand is a unit. The following factorization
accounts for the full valuation of that summand and determines
the residue after division.

\begin{theorem}\label{thm:poly}
Let $p>3$ be prime, $n\ge1$ and $0\le m<p$ integers. There exists
$Q_{n,m}(Y)\in\Z_{(p)}[Y]$ such that
\begin{equation}\label{eq:poly}
 \begin{aligned}
 S_{pn}(pY+m)-(-1)^m S_n(Y)&=(pn)^2 T_n(Y)Q_{n,m}(Y),\\
 Q_{n,m}(Y)&\equiv-\Eu_{p-3}(-m)\pmod p
 \end{aligned}
\end{equation}
coefficientwise. For $y\in\Z_p$ with $T_n(y)=0$ the two sums agree
with the indicated sign. For $y\in\Z_p$ with $T_n(y)\ne0$,
\[
 v_p\big(S_{pn}(py+m)-(-1)^mS_n(y)\big)
      \ge2+2v_p(n)+v_p(T_n(y)),
\]
with equality if and only if $\Eu_{p-3}(-m)\not\equiv0\pmod p$.
\end{theorem}

The distinction between integral coefficients and integral values
is useful here. The factor $T_n$ takes integral values on $\Z_p$
even though its leading coefficient is $(-1)^n/(n!)^2$. We first
locate its zeros in the difference at $m=0$. A recurrence for the
quotient then gives divisibility of its coefficients by descent on
the degree. At prime-power lengths Lucas's formula singles out two
digits of the parameter.

\begin{theorem}\label{thm:digits}
Let $p>3$, $x=\sum_{i\ge0}x_i p^i\in\Z_p$, $0\le x_i<p$,
$r\ge1$, $m=x_0$, $y=(x-m)/p$ and $u=x_r$. Then
\[
 \begin{aligned}
 S_{p^r}(x)-(-1)^mS_{p^{r-1}}(y)
 &\equiv p^{2r}u(u+1)\Eu_{p-3}(-x)\\
 &\equiv 2p^{2r}u(u+1)\sum_{j=0}^{m-1}\frac{(-1)^j}{(x-j)^2}
                                  \pmod{p^{2r+1}},
 \end{aligned}
\]
where the sum is empty if $m=0$. For $a_0=b/d$, $0<b<d$,
$(b,d)=1$, $p\nmid d$, put $b_0=b$ and define
\[
 1\le b_{i+1}<d,\qquad pb_{i+1}\equiv b_i\pmod d,\qquad
 a_i=b_i/d,\qquad m_i=pa_{i+1}-a_i .
\]
Then for every $r\ge1$,
\[
 \frac{G_{p^r}(a_0)-(-1)^{m_0}G_{p^{r-1}}(a_1)}{p^{2r}}
       \equiv-a_r(1-a_r)\Eu_{p-3}(a_0)\pmod p .
\]
\end{theorem}

For $f=3,4,8$ let $\chi_{-f}$ be the primitive quadratic character
of discriminant $-f$, extended by zero on nonunits. Its values on
the units in increasing order in $[1,f]$ are $1,-1$ for $f=3,4$
and $1,1,-1,-1$ for $f=8$. Put
\[
 B_{j,\chi}=f^{j-1}\sum_{a=1}^f\chi(a)B_j(a/f),\qquad
 D_{f,p}=-\frac{B_{p-2,\chi_{-f}}}{2(p-2)}\bmod p
   \quad(f=3,8),\qquad D_p=D_{3,p},
\]
where $f$ in the first formula is the conductor of $\chi$ and
$D_{f,p}$ is defined for primes $p>3$.
For $d\in\{2,3,4,6\}$ let
\[
 f_d(k)=T_k(-1/d),\quad F_d(N)=G_N(1/d),\quad
 F_{d,r}=F_d(p^r),\quad \epsilon_d=(-1)^{\lfloor p/d\rfloor}.
\]
In particular $F_{d,0}=1$. The two normalizations in the next
statement differ by the value of the omitted summand at a prime power.

\begin{corollary}\label{cor:sun}
For every prime $p>3$ and every $n,r\ge1$ we have
\begin{align}
 \frac{F_d(pn)-\epsilon_d F_d(n)}{n^2 f_d(n)}
     &\equiv-p^2\Eu_{p-3}(1/d)\pmod{p^3},\label{eq:sun}\\
 F_{d,r}-\epsilon_d F_{d,r-1}
     &\equiv p^{2r}\delta_{d,p}\pmod{p^{2r+1}}.\label{eq:pp}
\end{align}
The quotient in the first congruence belongs to $p^2\Z_p$ also when
$p\mid n$ or $f_d(n)\in p\Z_p$. With $h=p-3$ and $\ell=p-2$, the
last two columns of the following table are read in $\F_p$.
\[
 \renewcommand{\arraystretch}{1.32}
 \begin{array}{c|c|c|c|c}
 d&f_d(k)&\epsilon_d&-\Eu_h(1/d)&\delta_{d,p}\\ \hline
 2&\binom{2k}k^2/16^k&(\frac{-1}p)&-4E_h&-E_h\\
 3&\binom{2k}k\binom{3k}k/27^k&(\frac p3)&
             -\tfrac32 B_\ell(1/3)=-27D_p&-6D_p\\
 4&\binom{2k}k\binom{4k}{2k}/64^k&(\frac{-2}p)&
             -\Eu_h(1/4)=-32D_{8,p}&-6D_{8,p}\\
 6&\binom{3k}k\binom{6k}{3k}/432^k&(\frac{-1}p)&
              -20E_h&-\tfrac{25}9 E_h
 \end{array}
\]
For fixed $d,p$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
 \item $\delta_{d,p}\ne0$.
 \item $v_p(F_{d,r}-\epsilon_d F_{d,r-1})=2r$ for some $r\ge1$.
 \item $v_p(F_{d,r}-\epsilon_d F_{d,r-1})=2r$ for every $r\ge1$.
 \item For every $n\ge1$,
 $v_p(F_d(pn)-\epsilon_d F_d(n))=2+2v_p(n)+v_p(f_d(n))$.
\end{enumerate}
\end{corollary}

The first congruence of Corollary~\ref{cor:sun} gives, in the order
of the table, (5.6)--(5.9) of Z.-W. Sun \cite[Conjecture~5.4]{Sun2021}.
For example, $f_6(1)=5/36$ already has positive valuation at $5$.
The distinction between the two normalizations persists at this
prime for all the lengths $5^{r-1}$.

We now turn to the distribution of the residues occurring in
Corollary~\ref{cor:sun}. An $E$-irregular prime divides at least one of $E_2,E_4,\ldots,E_{p-3}$,
as in Ernvall \cite[\S1]{Ernvall1975}. The parameter $1/2$ singles
out the last index in this list. For example $19$ divides
$E_{10}=-50521$ but does not divide $E_{16}=19391512145$.
Me\v{s}trovi\'c \cite[\S\S1--3]{Mestrovic2014} found the three
primes $149,241,2946901$ below $10^7$ for which $p\mid E_{p-3}$
and conjectured that there are infinitely many such primes.
The normalization by generalized Bernoulli numbers relates the
question for $1/3$ to generalized irregularity \cite{Ernvall1983}.
We study the complementary nonvanishing conditions with the index
specified at each prime.

A related question for ordinary Bernoulli numbers arises from the
finite zeta residues $B_{p-j}/j\bmod p$ for odd $j\ge3$ and primes
$p>j$. Matsusaka
\cite[Theorem~1.1]{Matsusaka2026} used a determinant to prove
that at least one of the finite zeta values of weights three and
five is nonzero. Bachmann \cite[Main Theorem]{Bachmann2026} proved
the infinitude of non-Wolstenholme primes and of non-Wieferich
primes to base two. Tuma \cite[Theorems~1, 7 and 10]{Tuma2026}
considered quantitative comparisons of $B_{p-3}$ with rational
numbers. Ogarko \cite[Theorems~1, 9 and 10]{Ogarko2026} obtained
density estimates, including a lower natural density greater than
$0.29463$ for non-Wolstenholme primes. For linear combinations of
$1,B_{p-3}/3,B_{p-5}/5$ see Luo \cite[Theorem~1.1]{Luo2026}.
In the present setting the odd characters of conductors four and
three lead to two modular curves with different cusp structures.

For $c=a/b\in\Q$ in lowest terms with $b>0$, put
$h(c)=\log\max(1,|a|,b)$ and $\den(c)=b$. For a sequence
$y=(y_p)_{p\ge5}$, $y_p\in\F_p$, let
\[
 \mathcal P(y,c)=\{p\ge5:\ p\nmid\den(c),\ y_p\ne c\bmod p\}.
\]
For a set of primes $\mathcal S$ put $\mathcal S(X)=\mathcal S\cap[2,X]$,
and define its lower natural density and two lower weighted densities by
\[
 \begin{aligned}
 \underline d(\mathcal S)&=\liminf_{X\to\infty}
        \frac{\#\mathcal S(X)}{\pi(X)},\\
 \underline d_1(\mathcal S)&=\liminf_{X\to\infty}
        \frac{\sum_{p\in\mathcal S(X)}1/p}{\log\log X},&
 \underline d_2(\mathcal S)&=\liminf_{X\to\infty}
        \frac{\sum_{p\in\mathcal S(X)}(\log p)/p}{\log X}.
 \end{aligned}
\]
Here $\pi(X)$ counts all rational primes up to $X$.

\begin{theorem}\label{thm:density}
Let $c_X\in\Q$ satisfy $h(c_X)=o(X)$. For the two sequences in the
table below,
\[
 \liminf_{X\to\infty}\frac{\#\{p\le X:\ p\in\mathcal P(y,c_X)\}}
                              {\pi(X)}
       \ge \nu_L .
\]
For every fixed $c\in\Q$ one has
$\underline d_i(\mathcal P(y,c))\ge\omega_L$ for $i=1,2$.
The constants are
\[
 \renewcommand{\arraystretch}{1.35}
 \begin{array}{c|c|c|c}
 L&y_p&\nu_L&\omega_L\\ \hline
 4&E_{p-3}\bmod p&\frac{17205089}{304867800}>0.05643&
                   \frac{34433}{392760}>0.08766\\
 3&D_p&\frac{517427}{5348200}>0.09674&
                   \frac{2247}{13850}>0.16223 .
 \end{array}
\]
\end{theorem}

The family $c_X$ may depend on all the residues up to $X$. The
restriction on its logarithmic height has a converse in the form
of a linear lower bound when all the congruences hold.

\begin{corollary}\label{cor:applications}
Use the constants and the sequences of Theorem~\ref{thm:density}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The primes satisfying \textup{(c)} and \textup{(d)} of
Corollary~\ref{cor:sun} simultaneously for $d=2,6$ have lower natural
density at least $\nu_4$ and both lower weighted densities at least
$\omega_4$. For $d=3$ the corresponding bounds are $\nu_3,\omega_3$.

For $h(c_X)=o(X)$, the same lower limits for proportions up to $X$
hold for primes $p\nmid\den(c_X)$ satisfying
\[
 v_p(F_{d,r}-\epsilon_d F_{d,r-1}-p^{2r}c_X)=2r
              \quad\text{for every }r\ge1
\]
for each of $d=2,6$ separately, and for $d=3$ with its own bound.
For $d=2,6$ jointly the two shifts are $c_X,25c_X/9$, respectively.
For fixed shifts the corresponding weighted bounds hold as well.

\item For $h(c_X)=o(X)$ one has
\[
 \begin{gathered}
 \frac{\#\{p\in\mathcal P(y,c_X):\ \alpha_L X<p\le X\}}{\pi(X)}
 \ge \iota_L-o(1),\\
 (\alpha_4,\iota_4)=\left(\frac16,\frac{4811}{239850}\right),\quad
 (\alpha_3,\iota_3)=\left(\frac15,\frac{199}{8500}\right).
 \end{gathered}
\]
Both constants exceed $0.02$. The same interval bounds hold for
the simultaneous valuation equalities in the first paragraph of
\textup{(i)}.

\item If $p\nmid\den(c_X)$ and $y_p\equiv c_X\pmod p$ for every
$5\le p\le X$, then
\[
 h(c_X)\ge(\lambda_L-o(1))X,\qquad
 \lambda_4=\frac{269839}{7290000},\qquad
 \lambda_3=\frac{4003}{54450}.
\]
\end{enumerate}
\end{corollary}

The paper is organized as follows. Section~\ref{sec:factor} proves the factorization and the two
specializations. For the distribution question we use the fact that
$E_{p-3}/4$ and $D_p$ occur modulo $p$ as the constant terms of
Eisenstein series of weight $p-2$.
The positive coefficients below order $p$ reduce to divisor sums
with exponent $-2$. They can thus be obtained by integrating forms
of weight three twice. We use both Fricke eigenspaces and take
derivatives with respect to a coordinate on the Fricke quotient.
The theta series and its derivative complete the resulting six
functions to a system of eight.

Sections~\ref{sec:curves} and \ref{sec:wronskian} construct these
functions. Their analytic continuations control the sum of the
orders of vanishing at the available cusps by a Wronskian. This
gives a nonzero determinant with a prescribed proportion of rows
at each cusp. At level four the expansion at $1/2$ gives a large
power of two dividing the determinant, which we evaluate in
\S\ref{sec:norm} along with the archimedean bounds. At a prime
where the constant term agrees, a single polynomial represents
each column in both expansions modulo $p$ through the relevant
orders. In \S\ref{sec:local} we combine this rank estimate with
bounds for the negative elementary-divisor exponents coming from
the divisors in the Fourier coefficients. Section~\ref{sec:density}
then compares the estimates at all places and sums the resulting
inequality at a geometric sequence of scales.

\section{Factorization and special values}\label{sec:factor}

We begin with the contiguous relation used by Z.-H. Sun in the proof of
\cite[Theorem~2.1]{SunZHEuler2016}. Applied to both lengths, it gives a
difference equation for the quotient in Theorem~\ref{thm:poly}. The
leading coefficient of the operator in this equation is a unit even when
the length is divisible by $p$.

Put $P_N(x)=\prod_{1\le j<N}(1-x^2/j^2)$, with $P_1=1$. For $k\ge1$
the falling products in the two binomial coefficients give
\[
 T_k(x)=-\frac{x(x+k)}{k^2}P_k(x),\qquad
 T_k(x-1)=-\frac{x(x-k)}{k^2}P_k(x).
\]
Their mean is $P_{k+1}(x)-P_k(x)$. Summation, including the term at
zero, and a second multiplication of falling products give
\begin{equation}\label{eq:shift}
 S_N(x)+S_N(x-1)=2P_N(x),\qquad
 x^2P_N(x)=-N^2\binom{x}{N}\binom{-x}{N}.
\end{equation}
Since $S_N(0)=1$, the zeros of $P_N$ give $S_N(i)=(-1)^i$ for
$0\le i<N$. Moreover $S_N(-1-x)=S_N(x)$.

For $R(Y)=S_{pn}(pY)-S_n(Y)$ the evaluations at $0,\ldots,n-1$
therefore vanish. At $Y=-j$, $1\le j\le n$, the two evaluations are
$(-1)^{pj-1}$ and $(-1)^{j-1}$, again equal. These $2n$ points are
precisely the simple roots of $T_n$. There is consequently a polynomial
$Q\in\Q[Y]$ such that
\begin{equation}\label{eq:R}
 R(Y)=(pn)^2T_n(Y)Q(Y).
\end{equation}
We first determine the divisibility of the terms on the right of
\eqref{eq:shift} as the argument runs through a complete set of
residues.

\begin{lemma}\label{lem:unit}
Let $p>3$ be prime and $n\ge1$.
For $1\le b<p$ there is a polynomial $W_b\in\Z_{(p)}[Y]$ with
\[
 P_{pn}(pY+b)=(pn)^2T_n(Y)W_b(Y),\qquad W_b\equiv-b^{-2}\pmod p .
\]
Writing $K(Y)=\binom Yn\binom{-Y}n$, we also have
\[
 P_{pn}(pY)-P_n(Y)=-p^3 n^2 K(Y)D_0(Y)
 \quad\text{for some }D_0(Y)\in\Z_{(p)}[Y].
\]
\end{lemma}
\begin{proof}
In the numerator of $\binom{pY+b}{pn}$ separate the factors
$pY+b-i$ for $i=b+pj$, $0\le j<n$. Their product divided by the
product of the multiples of $p$ in $(pn)!$ gives $\binom Yn$. Thus
\[
 \binom{pY+b}{pn}=\binom Yn C_b(Y),\qquad
 C_b(Y)=
 \frac{\prod_{0\le i<pn,\ i\not\equiv b\bmod p}(pY+b-i)}
      {\prod_{1\le i\le pn,\ p\nmid i}i}.
\]
Every nonzero residue occurs $n$ times in each product modulo $p$,
so $C_b\equiv1$ coefficientwise. Write $-pY-b=p(-1-Y)+(p-b)$ and use
\eqref{eq:shift}. This gives
\[
 W_b(Y)=-\frac{C_b(Y)C_{p-b}(-1-Y)}{(pY+b)^2}.
\]
The factors at $i=0$ in the two numerators are $pY+b$ and $-pY-b$.
They cancel the square, proving both assertions about $W_b$.

At $b=0$ separate the indices divisible by $p$ directly in $P_{pn}$.
The result is $P_n(Y)U_0(Y)$, where
\[
 U_0(Y)=\prod_{\substack{1\le i<pn\\p\nmid i}}(1-p^2Y^2/i^2).
\]
The coefficient of $Y^2$ is divisible by $p^3$, since inversion
permutes the nonzero residues and
$\sum_{a=1}^{p-1}a^2=p(p-1)(2p-1)/6\equiv0\pmod p$.
All higher coefficients are divisible by $p^4$. Writing
$U_0-1=p^3Y^2D_0(Y)$ and using $Y^2P_n(Y)=-n^2K(Y)$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Iterating \eqref{eq:shift} through $p$ steps at length $pn$ and
subtracting one step at length $n$ gives
\[
 R(Y)+R(Y-1)=2(P_{pn}(pY)-P_n(Y))
       +2\sum_{j=1}^{p-1}(-1)^jP_{pn}(pY-j).
\]
For every term of the sum, $pY-j=p(Y-1)+(p-j)$. The common
factor from Lemma~\ref{lem:unit} is therefore $(pn)^2T_n(Y-1)$,
and the remaining alternating sum is
\[
 L_0(Y)=\sum_{j=1}^{p-1}(-1)^jW_{p-j}(Y-1)
       \equiv-\sum_{j=1}^{p-1}(-1)^j j^{-2}=0\quad\text{in }\F_p
\]
by pairing $j$ with $p-j$. The consecutive factors in the binomials
give $YT_n(Y)=(Y+n)K(Y)$ and $YT_n(Y-1)=(Y-n)K(Y)$. Multiply the
recurrence by $Y$, use \eqref{eq:R}, and cancel $(pn)^2K(Y)$ in
$\Q[Y]$. We obtain
\begin{equation}\label{eq:descent}
 (Y+n)Q(Y)+(Y-n)Q(Y-1)=-2pYD_0(Y)+2(Y-n)L_0(Y).
\end{equation}
The right side belongs to $p\Z_{(p)}[Y]$. The operator on the left
takes $Y^j$ to $2Y^{j+1}$ plus lower terms in $\Z[Y]$. Hence the
leading coefficient of any nonzero $Q$ satisfying \eqref{eq:descent}
belongs to $p\Z_{(p)}$. Subtraction of the image of the leading
monomial and descent on the degree show that $Q\in p\Z_{(p)}[Y]$.

In the $m$ remaining steps all arguments $pY+m-j$, $0\le j<m$,
have the same quotient variable $Y$. Thus the required polynomial is
\begin{equation}\label{eq:alt}
 Q_{n,m}=(-1)^m Q+2\sum_{j=0}^{m-1}(-1)^jW_{m-j}
 \equiv-2\sum_{j=0}^{m-1}\frac{(-1)^j}{(m-j)^2}\pmod p .
\end{equation}
From the generating function,
$\Eu_h(X+1)+\Eu_h(X)=2X^h$ and $\Eu_h(1-X)=(-1)^h\Eu_h(X)$.
The coefficients are in $\Z[1/2]$, by multiplication by $e^z+1$.
For $h=p-3$ we have $\Eu_h(0)=\Eu_h(1)=0$, since $h$ is positive
and even. Iterating the first identity from $m$ down to $1$ gives
$\Eu_h(-m)=\Eu_h(m+1)=2\sum_{j=0}^{m-1}(-1)^j(m-j)^h$.
This proves the congruence by Fermat's theorem, including $m=0$.

For $y\in\Z_p$ every $\binom yk$ is integral by continuity from the
nonnegative integers. Evaluating the factorization gives equality
of the signed sums at a root of $T_n$. Elsewhere the valuation in
excess of $2+2v_p(n)+v_p(T_n(y))$ is $v_p(Q_{n,m}(y))$.
Its vanishing is determined by \eqref{eq:alt}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:digits}]
If $v=\sum_i v_ip^i$ is a nonnegative integer, then
$(1+Z)^v\equiv\prod_i(1+Z^{p^i})^{v_i}\pmod p$. On comparing
coefficients one obtains $\binom vk\equiv\prod_i\binom{v_i}{k_i}$
for $k=\sum_i k_i p^i$. For fixed $k$ the product depends on only
finitely many digits, so continuity extends the formula to $\Z_p$.
The digits of $-1-y$ are $p-1-y_i$, as follows by subtraction from
$p^s-1$ modulo $p^s$ for every $s$. Consequently
\[
 T_{p^{r-1}}(y)\equiv y_{r-1}(p-1-y_{r-1})\equiv-u(u+1)\pmod p .
\]
Use Theorem~\ref{thm:poly} with $n=p^{r-1}$ and then
\eqref{eq:alt}, observing that $x-j\equiv m-j\ne0$ for $0\le j<m$.
In particular the correction vanishes at either endpoint $u=0,p-1$.

For the rational specialization, $pb_{i+1}-b_i$ is a multiple of $d$
strictly between $-d$ and $pd$, so $0\le m_i<p$. The identity
$-a_i=m_i+p(-a_{i+1})$ shows that $m_i$ is the digit of $-a_0$ in
position $i$. At $x=-a_0$ the shorter argument is $-a_1$, whereas
$u=m_r\equiv-a_r\pmod p$. The formula follows.
\end{proof}

For $p>d$, the factor $a_r(1-a_r)$ is a unit for every $r$. In
general it is a unit precisely when $p\nmid b_r(d-b_r)$, a condition
which can be tested on one period of the permutation induced by
$p^{-1}$ on the reduced residues modulo $d$.

To deduce Corollary~\ref{cor:sun}, we first record the elementary
character calculations also needed at level three. For $p\nmid a$, write the multiples $aj$, $1\le j\le(p-1)/2$,
as signed least absolute residues. Their absolute values permute
$1,\ldots,(p-1)/2$ since no two indices are equal up to sign modulo
$p$. If $s$ signs are negative, multiplying gives
$a^{(p-1)/2}\equiv(-1)^s$. The positive sign characterizes squares,
as the $(p-1)/2$ distinct nonzero squares already exhaust the roots
of $X^{(p-1)/2}-1$. For $a=-1,2,3$ the numbers of negative signs are
respectively $(p-1)/2$, $(p-1)/2-\lfloor p/4\rfloor$ and
$\lfloor p/3\rfloor-\lfloor p/6\rfloor$, the last count coming from
$p/2<3j<p$. In particular $(3/p)$ is positive in classes $1,11$
and negative in classes $5,7$ modulo $12$, and $(-3/p)=(p/3)$.

\begin{proof}[Proof of Corollary~\ref{cor:sun}]
Each binomial expression in the table starts at $1$ and the ratio
of its $k$th term to the preceding term is
$(dk-1)(dk-d+1)/(dk)^2$. This proves the formulas for $f_d$.
As $p\equiv\pm1\pmod d$, every $a_i$ starting at $1/d$ is either
$1/d$ or $1-1/d$. Hence $T_n(-a_i)=f_d(n)$ and
$a_i(1-a_i)=(d-1)/d^2$. The digit $m_0$ is $(p-1)/d$ if
$p\equiv1\pmod d$, and $p-1-\lfloor p/d\rfloor$ otherwise.
Both have the parity of $\lfloor p/d\rfloor$. The character counts
above, on reducing $p$ modulo $4,6,8,12$ in the four cases,
give the stated $\epsilon_d$. Evaluating Theorem~\ref{thm:poly} at
$Y=-a_1$ gives the equality in $\Q_p$
\[
 \frac{F_d(pn)-\epsilon_d F_d(n)}{n^2 f_d(n)}
       =p^2Q_{n,m_0}(-a_1).
\]
Here $f_d(n)$ is nonzero. The right side gives the required integrality
and reduction for every $n$. Theorem~\ref{thm:digits} gives the other
congruence with $\delta_{d,p}=-(d-1)\Eu_h(1/d)/d^2$.

We calculate these polynomial values. The relation
$\sum_{i=0}^j\binom{j+1}i B_i=0$ for $j\ge1$, obtained by multiplying
by $e^z-1$, shows inductively that $B_j\in\Z_{(p)}$ for $j\le p-2$.
Since $B_j(X)=\sum_{i=0}^j\binom ji B_iX^{j-i}$, the same holds for every
coefficient. For later use, at $j=p-1$ the same relation gives
\begin{equation}\label{eq:bernp}
 p B_{p-1}\equiv-1\pmod p ,
\end{equation}
since all the intervening binomial coefficients are divisible by $p$.
The defining series, on replacing $z$ by $-z$ and on summing the two
translates with step $1/2$, yield
\[
 B_\ell(1-X)=(-1)^\ell B_\ell(X),\qquad
 B_\ell(X/2)+B_\ell((X+1)/2)=2^{1-\ell}B_\ell(X).
\]
Using $1/(e^z+1)=1/(e^z-1)-2/(e^{2z}-1)$ gives
\[
 \Eu_h(X)=\frac2\ell\big(B_\ell(X)-2^\ell B_\ell(X/2)\big)
 \quad(\ell=h+1=p-2).
\]
We work in $\F_p$, where $2^{1-\ell}=4$, $2^\ell=1/2$ and
$2/\ell=-1$. First $\Eu_h(1/2)=2^{-h}E_h=4E_h$.
Next $B_\ell(1/6)=5B_\ell(1/3)$ and
$D_p=-3^{\ell-1}B_\ell(1/3)/\ell=B_\ell(1/3)/18$, giving
$\Eu_h(1/3)=27D_p$. If $u=B_\ell(1/8)$ and $v=B_\ell(3/8)$, then
$u-v=4B_\ell(1/4)$, whence
\[
 \Eu_h(1/4)=(u+v)/4,\qquad
 B_{\ell,\chi_{-8}}=2\cdot8^{\ell-1}(u+v)=(u+v)/32.
\]
Thus $\Eu_h(1/4)=32D_{8,p}$. Finally the identity
$1-w+w^2=(1+w^3)/(1+w)$ in the Euler generating function gives
$\sum_{j=0}^2(-1)^j\Eu_h((X+j)/3)=3^{-h}\Eu_h(X)$.
At $X=1/2$ this reads $2\Eu_h(1/6)=(1+3^{-h})\Eu_h(1/2)$ by
reflection, giving $20E_h$.

The prime-power formula makes (a), (b) and (c) equivalent. By the
factorization, (d) holds precisely when $\Eu_h(1/d)\ne0$ modulo $p$.
The factor $(d-1)/d^2$ is a unit except at $(d,p)=(6,5)$, where
$\Eu_2(1/6)=-5/36$ and $\delta_{6,5}=0$ in $\F_5$. Thus (a) and
(d) are equivalent also there. In fact the digit computation gives
$f_d(p^{r-1})\equiv(d-1)/d^2$ for every $r$, so that the contribution
of this term to (d) is positive at $(6,5)$ for every such length.
\end{proof}

There is a common interpretation of the two residues that enter the
prime density estimates. By the definition of $B_{j,\chi}$ we have
\[
 \sum_{j\ge0} B_{j,\chi_{-4}}\frac{z^j}{j!}
 =\frac{z(e^z-e^{3z})}{e^{4z}-1}=-\frac{z}{2\cosh z}.
\]
In particular, as an equality of rational numbers,
\begin{equation}\label{eq:eulerconstant}
 -\frac{B_{p-2,\chi_{-4}}}{2(p-2)}=\frac{E_{p-3}}4 .
\end{equation}
This identifies $E_{p-3}/4\bmod p$ and $D_p$ with the reductions
modulo $p$ of the constant terms of Eisenstein series of weight
$p-2$ at levels four and three.

\section{Modular curves and Eisenstein series}\label{sec:curves}

The key to comparing the constant terms at different primes is that
the positive Fourier coefficients in weight $p-2$, up to order $p-1$,
are reductions of a single sequence of rational numbers. We shall
integrate forms of weight three twice to obtain this sequence.
We first describe coordinates in which forms of arbitrarily large
weight can be compared at the cusps. We treat the two levels together
where possible, using the conventions for modular curves and characters
of \cite[Chs.~1, 2, 4]{DiamondShurman2005} and
\cite[Chs.~3, 4]{Washington1997}.

\subsection{Level-one forms and Fricke eigenspaces}
Let $\mathfrak H$ be the upper half-plane, $q=e^{2\pi i\tau}$ and
$\partial=q\,d/dq=(2\pi i)^{-1}d/d\tau$. For
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in
\mathrm{SL}_2(\R)$ put
\[
 j_g(\tau)=c\tau+d,\quad g\tau=(a\tau+b)/j_g(\tau),\quad
 (f|_k g)(\tau)=j_g(\tau)^{-k}f(g\tau).
\]
For $L=4,3$ let $\Gamma_0(L)$ consist of the integral matrices of
this group with $L\mid c$. Set
\[
 W_L=\begin{pmatrix}0&-1/\sqrt L\\ \sqrt L&0\end{pmatrix},
 \qquad \Gamma_0^+(L)=\langle\Gamma_0(L),W_L\rangle .
\]
Conjugation by $W_L$ replaces $(a,b,c,d)$ by
$(d,-c/L,-Lb,a)$, and $W_L^2=-I$. Write $X_0(L)$ for the compact
curve of $\Gamma_0(L)$ and $X_0^+(L)$ for its quotient by the
induced involution.

We recall briefly how orders on these curves are counted. Translation
and inversion generate $\mathrm{SL}_2(\Z)$ by the Euclidean algorithm.
Every orbit meets $|\Re\tau|\le1/2$, $|\tau|\ge1$, by maximizing the
ordinate $\Im\tau/|c\tau+d|^2$ and translating. There are only finitely
many lower rows with bounded $|c\tau+d|$, uniformly on compact subsets
of $\mathfrak H$. For a given lower row the possible images differ by
translations, so the action is properly discontinuous. A finite-index
subgroup, in particular $\Gamma_0(L)$ by reduction modulo $L$, needs
only finitely many translates of this region. The ends are represented
by primitive columns up to sign and the group action. After taking the
end to infinity the stabilizer modulo sign is generated by a translation
of width $w$. Sufficiently high half-planes meet only their stabilizer
translates, since for integral matrices with $c\ne0$ the image has
ordinate at most $1/\Im\tau$. Thus adjoining the origin in the parameter
$e^{2\pi i\tau/w}$ compactifies each end. Scaling the matrix to width
one gives the parameters used below. Holomorphy at a cusp means boundedness
of the corresponding slash there, allowing fractional exponents for a
character.

At an interior fixed point a disc coordinate taking the point to zero
makes the stabilizer a finite cyclic group of rotations. Its order
$e$ modulo sign divides the order of vanishing upstairs of an invariant
function, and the quotient coordinate is the $e$th power of the disc
coordinate. The same local description applies to a finite quotient
of the compact curve, by averaging a coordinate with the inverse
linear character of its stabilizer. For a meromorphic function on a
compact curve the sum of the orders is zero, by integrating its
logarithmic derivative around the boundaries of coordinate polygons
and cancelling common edges. A function with a single simple pole
is therefore a coordinate on the sphere, since subtracting any finite
value gives exactly one simple zero.

For integers $k\ge2$ put $c_k=(-2\pi i)^k/(k-1)!$. Set $\Ek_0=1$,
and for even $k\ge4$ put
\[
 \Ek_k(\tau)=\frac1{2\zeta(k)}
       \sum_{(m,n)\ne(0,0)}(m\tau+n)^{-k}.
\]
Here and below lattice sums of weight at least three converge normally
on compact sets by comparison with $(m^2+n^2)^{-k/2}$. A change of
variables proves modularity. The Fourier expansions we need are
\begin{align}
 \sum_{n\in\Z}(z+n)^{-k}
   &=c_k\sum_{h\ge1}h^{k-1}e^{2\pi i h z}
       \quad (z\in\mathfrak H,\ k\ge2),\label{eq:lips}\\
 \Ek_k&=1-\frac{2k}{B_k}\sum_{n\ge1}\sum_{d\mid n}d^{k-1}q^n
       \quad(k\ge4\text{ even}).\label{eq:eisone}
\end{align}
Indeed the Fourier integral at index $h$ in the first formula unfolds
to the integral of $z^{-k}e^{-2\pi i h z}$ along a horizontal line
above zero. Closing below for $h>0$ gives $-2\pi i$ times the residue
at zero and closing above for $h\le0$ gives zero. The Bernoulli
generating function gives $B_k'=kB_{k-1}$ and
$B_k(1)-B_k(0)=0$ for $k\ne1$. Integration by parts down to
$B_1(X)=X-1/2$ gives mean zero for $k\ge1$ and
\begin{equation}\label{eq:bernFourier}
 B_k(x)=-\frac{k!}{(2\pi i)^k}\sum_{h\ne0}\frac{e^{2\pi i h x}}{h^k}
       \quad(0\le x\le1,\ k\ge2).
\end{equation}
The absolutely convergent series equals the continuous periodic
function with these coefficients, by uniqueness of Fourier coefficients
(for example, convolution with $n^{-1}|\sum_{j=0}^{n-1}e^{2\pi i jx}|^2$
converges uniformly to any continuous periodic function, as the kernel
has integral one and tends uniformly to zero away from the integers).
At $x=0$ this evaluates $2\zeta(k)$ for even $k$, and summing
\eqref{eq:lips} over the two signs of $m$ gives \eqref{eq:eisone}.
In particular $\Ek_4=1+240q+\cdots$, and \eqref{eq:bernp} gives
$\Ek_{p-1}\equiv1\pmod p$ for $p>3$.

We shall use the product and transformation of the discriminant.
For $z\in\mathfrak H$ and $s=e^{\pi i z}$ define
\[
 \vartheta_3(z)=\sum_{n\in\Z}s^{n^2},\qquad
 \vartheta_4(z)=\sum_{n\in\Z}(-1)^n s^{n^2},\qquad
 \vartheta_2(z)=\sum_{n\in\Z}s^{(n+1/2)^2}.
\]
Translation by one interchanges $\vartheta_3,\vartheta_4$ and
multiplies $\vartheta_2$ by $e^{\pi i/4}$. Inversion multiplies
all three by $(-iz)^{1/2}$, with $\vartheta_2,\vartheta_4$
interchanged and $\vartheta_3$ fixed. Indeed the Fourier transform
with kernel $e^{-2\pi iux}$ of $e^{\pi iz x^2}$ is
$(-iz)^{-1/2}e^{-\pi iu^2/z}$, by the Gaussian integral on the
imaginary axis and analytic continuation, taking the positive square
root there. Expanding the periodization in a Fourier series gives the
inversion formula at zero. Evaluation at $1/2$ multiplies the Fourier
coefficients by $(-1)^n$, giving the other two formulas by inversion.
The Gaussian integral follows by squaring and using polar coordinates,
and the transform by differentiation in $u$ and integration by parts.

For completeness the product identity in this normalization is
\begin{equation}\label{eq:jacobi}
 \sum_{n\in\Z}s^{n^2}v^n
 =\prod_{m\ge1}(1-s^{2m})(1+s^{2m-1}v)(1+s^{2m-1}/v).
\end{equation}
Both sides satisfy $f(s^2v)=s^{-1}v^{-1}f(v)$ on $\C^\times$,
so the constant Laurent coefficient suffices. With $u=s^2$ and
$D_j=\prod_{h=1}^j(1-u^h)$ the coefficient of $v^j$ in
$\prod_{m\ge1}(1+s^{2m-1}v)$ is $s^{j^2}/D_j$, by subtracting
$1,\ldots,j$ from the chosen increasing indices and summing the
successive nonnegative differences. The required constant is
$\prod_{h\ge1}(1-u^h)\sum_{j\ge0}u^{j^2}/D_j^2=1$.
Indeed the generating function of partitions is the reciprocal product,
and removing the largest square of side $j$ at the upper left of the
partition diagram leaves two independent partitions with parts at
most $j$ after transposing the one to its right.

Taking $v=1,-1,s$ proves nonvanishing of the three theta constants on
$\mathfrak H$. Multiplication gives
$\vartheta_2\vartheta_3\vartheta_4=2s^{1/4}\prod_{m\ge1}(1-s^{2m})^3$,
since $\prod_{m\ge1}(1+s^{2m})(1-s^{4m-2})=1$. It follows that
\begin{equation}\label{eq:Delta}
 \Delta(\tau)=q\prod_{m\ge1}(1-q^m)^{24}
   =2^{-8}(\vartheta_2(\tau)\vartheta_3(\tau)\vartheta_4(\tau))^8
\end{equation}
is a form of weight twelve on the full modular group, with a simple
zero at its unique cusp and no other zeros. In particular a holomorphic
form of weight $12j$ on this group vanishing to order $>j$ at the
cusp is zero, since division by $\Delta^j$ gives a holomorphic function
on the compact curve vanishing at one point.

We now introduce the Eisenstein series in the two Fricke eigenspaces.
For each level $L$ put $\chi=\chi_{-L}$. For odd $k\ge3$ define
\begin{equation}\label{eq:lattice}
 \begin{aligned}
 a_k(n)&=\sum_{d\mid n}\chi(d)d^{k-1},&
 b_k(n)&=\sum_{d\mid n}\chi(n/d)d^{k-1},\\
 A_k&=-\frac{B_{k,\chi}}{2k}+\sum_{n\ge1}a_k(n)q^n,&
 C_k&=\sum_{n\ge1} b_k(n)q^n,\qquad
 J_k^\pm=A_k\pm L^{(k-1)/2}C_k .
 \end{aligned}
\end{equation}
These forms have character $\chi(d)$ on $\Gamma_0(L)$. The Fricke
eigenvalues of $J_k^+,J_k^-$ are $-i,+i$, respectively. At level
four put
\[
 \gamma=\gamma_{1/2}=\begin{pmatrix}1&-1/2\\2&0\end{pmatrix},
 \qquad \gamma z=\tfrac12-\tfrac1{4z},\qquad r=e^{2\pi iz},\quad Q=r^2.
\]
The expansion needed at the cusp $1/2$ is
\begin{equation}\label{eq:secondJ}
 J_k^\pm|_k\gamma=-i\sum_{\substack{n\ge1\\ n\ {\rm odd}}}
                  (\chi(n)\pm1)a_k(n)r^{n/2}.
\end{equation}

To prove the assertions, consider the two sums
\[
 \frac{L^k}{2i\sqrt L\,c_k}\sum_{(m,n)\ne(0,0)}
     \frac{\chi(n)}{(Lm\tau+n)^k},\qquad
 \frac1{2c_k}\sum_{(m,n)\ne(0,0)}\frac{\chi(m)}{(m\tau+n)^k}.
\]
For the first sum split $n$ into classes modulo $L$ and use
\eqref{eq:lips} and
$\sum_{a\bmod L}\chi(a)e^{2\pi iha/L}=i\sqrt L\,\chi(h)$,
obtained by subtracting the two exponentials. The terms with $m<0$
duplicate those with $m>0$. The constant from $m=0$ is
$L^k\sum_{n\ge1}\chi(n)n^{-k}/(i\sqrt L\,c_k)$, equal to
$-B_{k,\chi}/(2k)$ on inserting \eqref{eq:bernFourier} in the
definition of $B_{k,\chi}$. The second sum has zero constant and
\eqref{eq:lips} gives $b_k(n)$ directly. Thus the sums are $A_k,C_k$.
Under $g\in\Gamma_0(L)$ the changes of indices are
$(ma+nc/L,Lmb+nd)$ and $(ma+nc,mb+nd)$, with
$\chi(a)=\chi(d)=\chi(d)^{-1}$. Substitution of $W_L$ gives
\begin{equation}\label{eq:fricke}
 A_k|_kW_L=-iL^{(k-1)/2}C_k,\qquad
 C_k|_kW_L=-iL^{(1-k)/2}A_k .
\end{equation}
At level four $a_k(2n)=a_k(n)$ and $b_k(2n)=2^{k-1}b_k(n)$.
Taking twice the even part minus the whole series yields
\[
 A_k(\tau+1/2)=2A_k(2\tau)-A_k(\tau),\quad
 C_k(\tau+1/2)=2^k C_k(2\tau)-C_k(\tau).
\]
Applying \eqref{eq:fricke} gives
$A_k|_k\gamma=-i(C_k(z/2)-2^{k-1}C_k(z))$ and
$C_k|_k\gamma=-i2^{1-k}(A_k(z/2)-A_k(z))$.
Only odd indices remain, and there $b_k(n)=\chi(n)a_k(n)$.
This proves \eqref{eq:secondJ}. In particular the two signs select
$n\equiv1,3\pmod4$, respectively. These expansions prove holomorphy
at all cusps, as the lists below show.

\subsection{Modular curves of levels four and three}
At level four, substitution of $2\tau$ for the variable conjugates $\Gamma_0(4)$
to $\Gamma(2)$, the kernel of reduction modulo two, and $W_4$ to
inversion. The upper and lower shears by two, together with $-I$,
generate $\Gamma(2)$. In the primitive first column subtract the
nearest even multiple of the smaller entry from the larger in absolute
value. The parities are different, so a nonzero tie cannot occur.
The larger absolute value decreases until the column is $(\pm1,0)^t$,
when the upper shear suffices. Reduction modulo two gives three cusp
classes, represented in the doubled variable by $\infty,0,1$.
Indeed two matrices with identical first columns modulo two agree
modulo two after a right translation fixing infinity. Normality gives
width two for all three. In the original variable we may use
$I,W_4,\gamma$ as scaling matrices of width one. There are no elliptic
points on the open curve, since an elliptic integral matrix in
$\Gamma(2)$ would have trace zero and $bc=-1-a^2\equiv2\pmod4$,
impossible for even $b,c$.

Define
\begin{equation}\label{eq:coord4}
 G=\vartheta_3(2\tau)^2,\quad
 \lambda=\frac{\vartheta_2(2\tau)^4}{G^2},\quad
 H=1-2\lambda,\quad t=\frac{\lambda(1-\lambda)}{16},\quad
 P=G^4,\quad B=tP .
\end{equation}
We use the unindexed letters $P,B$ for modular forms of equal weight
and retain $P_N(x),B_j(X)$ for the polynomials of \S\ref{sec:factor}.
Splitting the
sum and difference of the two summation indices according to parity
gives
\[
 \begin{aligned}
 \vartheta_3(z)^2&=\vartheta_3(2z)^2+\vartheta_2(2z)^2,&
 \vartheta_4(z)^2&=\vartheta_3(2z)^2-\vartheta_2(2z)^2,\\
 \vartheta_2(z)^2&=2\vartheta_2(2z)\vartheta_3(2z).
 \end{aligned}
\]
Thus $\vartheta_3^4=\vartheta_2^4+\vartheta_4^4$. Translation and
inversion give $G|_1 W_4=-iG$ and $\lambda(W_4\tau)=1-\lambda(\tau)$.
Translation by one in $\tau$ fixes both $G$ and $\lambda$, as does
its conjugate by $W_4$ under the respective slashes. Including $-I$
shows that $G$ has character $\chi_{-4}(d)$ on $\Gamma_0(4)$ and
$\lambda$ is invariant there.

For a modular form we use a subscript $\gamma$ for the weight slash,
and for a function of weight zero for composition. Since
$2\gamma z=1-1/(2z)$,
\[
 G_\gamma=-i\vartheta_2(2z)^2,\qquad
 \lambda_\gamma=1-1/\lambda(z),\qquad H_\gamma=2/\lambda(z)-1.
\]
The series $\lambda=16q+O(q^2)$ has a single simple pole at $1/2$
and is regular everywhere else. Thus $\lambda$ is a coordinate on
$X_0(4)$, and $t$ is a coordinate on $X_0^+(4)$ with
$H^2=1-64t$. The cusps $\infty,0$ of the former curve have image
$t=0$. The involution fixes the cusp $1/2$ and the point $H=0$,
giving branch values $\infty,1/64$. In particular $Q=r^2$ is a
parameter at the second cusp of the quotient, as the expansions below show. More precisely we have
\begin{equation}\label{eq:gamma}
 \begin{gathered}
 G_\gamma=-4ir^{1/2}g_0,\qquad H_\gamma=\frac{h_0}{8r},\qquad
 P_\gamma=256Q g_0^4,\qquad B_\gamma=-b_0/16,\\
 t_\gamma=-\frac{b_0}{4096Q g_0^4},\qquad
 g_0,h_0,b_0\in1+Q\Z[[Q]] .
 \end{gathered}
\end{equation}
Indeed $g_0=(\sum_{n\ge0}Q^{n(n+1)/2})^2$,
$b_0=\vartheta_3(2z)^4\vartheta_4(2z)^4$ and
$h_0=(\vartheta_3(2z)^4+\vartheta_4(2z)^4)/(2g_0^2)$.
Replacing $r$ by $-r$ interchanges the two fourth powers. Their mean
is the even part of an integral series.

A holomorphic form of weight $k$ and character $\chi_{-4}^k$ is
$G^k$ times a polynomial in $\lambda$ of degree at most
$\lfloor k/2\rfloor$. Indeed $G$ has order $1/2$ at the only possible
pole of the quotient. The Fricke action on $H$ is negation, so a
Fricke eigenform is of the form $G^k H^\delta P_0(t)$,
$\delta\in\{0,1\}$, with $2\deg P_0+\delta\le k/2$.
Two useful consequences are
\begin{equation}\label{eq:forms4}
 \Ek_4(2\tau)=P-16B,\qquad \Delta(2\tau)=PB^2 .
\end{equation}
In fact full-group forms at $2\tau$ transform on $\Gamma_0(4)$ by
the conjugation above, and their slashes by $W_4,\gamma$ give the
same form at twice the local variable. The first quotient by $G^4$
is linear in $t$ and determined by $G=1+4q+O(q^2)$ and $t=q+O(q^2)$.
The quotient of the second form by $G^{12}$ has double zeros at
$\lambda=0,1$ and pole order at most four at $\lambda=\infty$,
since $\Delta(2z)$ has order two in $r$. Its leading term gives
$t^2$, proving the second formula.

At level three, the theta series of the $A_2$ lattice is
\[
 G=\sum_{a,b\in\Z}q^{a^2+ab+b^2}=1+6q+O(q^3).
\]
Let $M=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$
be its Gram matrix. Diagonalization and the one-variable Gaussian
formula give
\[
 \int_{\R^2} e^{\pi i z\,{}^txMx-2\pi i\,{}^tu x}\,dx
   =\frac{1}{(-iz)\sqrt{\det M}}\exp(-\pi i\,{}^tu M^{-1}u/z).
\]
Periodizing on $\Z^2$ and evaluating at zero gives
$G(-1/(3\tau))=-i\sqrt3\,\tau G(\tau)$ since $\det M=3$ and
$3M^{-1}$ becomes $M$ on changing one sign. Thus $G|_1W_3=-iG$.

Translation, the lower shear by three and $-I$ generate $\Gamma_0(3)$.
In a first column $(a,c)^t$ reduce $c$ by multiples of $3a$ to
$|c|\le3|a|/2$, then, if $c\ne0$, reduce $a$ by multiples of $c$
to at most $3|a|/4$ in absolute value. Since $3\nmid a$ this process
ends with $c=0$. The lower shear is conjugate by $W_3$ to inverse
translation. Hence $G$ has character $\chi_{-3}(d)$ on $\Gamma_0(3)$.
There are two cusps. A primitive column with $3\mid c$ occurs as a
first column in this group, and otherwise as a second column since
$uc-3va=1$ is soluble. The two classes are distinct and interchanged
by $W_3$, so $I,W_3$ give width-one parameters.

The unique zero of $G$ modulo $\Gamma_0(3)$ is simple on $\mathfrak H$
and occurs at $z_0=1/2+i/(2\sqrt3)$. Indeed
$\left(\begin{smallmatrix}1&-1\\3&-2\end{smallmatrix}\right)$ fixes
$z_0$ with character one and lower factor $e^{2\pi i/3}$, forcing a
zero. Its stabilizer modulo sign has order three, since it is cyclic
and integral elliptic traces are $0,\pm1$, giving only orders two
and three. The invariant function $G^{12}/\Delta(\tau)$ has only the
two cusp poles, of orders $1,3$, by
$\Delta|_{12}W_3=3^6\Delta(3\tau)$. The zero at $z_0$ already has
order at least four on the curve. Equality of the two divisor degrees
proves the assertion. Any other elliptic point would force another
zero, as its lower factor would be nonreal and the character real.

Now take the forms of \eqref{eq:lattice} at $L=3$, and put
\begin{equation}\label{eq:coord3}
 H=-9J_3^+/G^3,\qquad t=(1-H^2)/108,\qquad P=G^6,\qquad B=tP .
\end{equation}
Since $B_3(1/3)=1/27$, we get $B_{3,\chi_{-3}}=2/3$,
$H=1-54q+O(q^2)$ and $t=q+O(q^2)$. The function $H$ is invariant
on $\Gamma_0(3)$ and changes sign under $W_3$. It is nonconstant
and has at most a simple pole on the curve at $z_0$, with no other
poles. Hence $H$ is a coordinate on $X_0(3)$ and $t$ one on
$X_0^+(3)$. The latter has one cusp at $t=0$. Its other exceptional
values are $1/108$, from $H=0$, and infinity, where the pole of
$t$ has order six upstairs. Division by $G^k$ shows that forms of
weight $k$ and character $\chi_{-3}^k$ holomorphic at both cusps and
in $\mathfrak H$ give polynomials in $H$ of degree at most
$\lfloor k/3\rfloor$. For a Fricke eigenform this yields
$G^k H^\delta P_0(t)$ with $2\deg P_0+\delta\le k/3$.

The pole of $t$ at $z_0$ cancels the zero of $G^6$. Thus $B$ has
only the two simple cusp zeros. Using
$\Delta(3\tau)|_{12}W_3=3^{-6}\Delta(\tau)$, the quotient
$B^4/(\Delta(\tau)\Delta(3\tau))$ is invariant and has no poles.
Its constant term is one. Taking the fourth root with leading term
$q$ gives
\begin{equation}\label{eq:eta3}
 B^4=\Delta(\tau)\Delta(3\tau),\qquad
 B=q\prod_{n\ge1}(1-q^n)^6(1-q^{3n})^6.
\end{equation}

For the rest of the proof write $\xi(g)=\chi_{-L}(d)$ on
$\Gamma_0(L)$, extended by $\xi(W_L)=-i$. This is the character
of $G$ on $\Gamma_0^+(L)$ by the transformations just proved, and
$H(g\tau)=\xi(g)^2H(\tau)$. The constants used in the differential equation and in the
normalization of the residues are given by
\[
 \begin{array}{c|rrrr}
 L&\eta&\kappa&\mu&\omega\\ \hline
 4&4&64&4&1/4\\
 3&6&108&6&1
 \end{array}
 \qquad
 P=G^\eta,\quad H^2=1-\kappa t,\quad
 [q^0]A_{p-2}\equiv\omega y_p\pmod p .
\]
Here $y_p=E_{p-3}\bmod p$ for $L=4$ and $y_p=D_p$ for $L=3$,
by \eqref{eq:eulerconstant}. Let
\[
 \tht=t\,d/dt,\qquad W=(G^2H)^{-1},\qquad U=\tht G/G,\qquad
 \rho_0=\frac{\kappa t}{2(1-\kappa t)},\qquad
 \rho_1=\frac{\mu t}{1-\kappa t}.
\]
In particular $W$ is a function, whereas $W_L$ denotes the matrix.

\begin{lemma}\label{lem:pf}
At either level we have
\begin{equation}\label{eq:pf}
 \tht=W\partial,\quad
 \tht^2G=\rho_0\tht G+\rho_1G,\quad
 \frac{\tht H}{H}=-\rho_0,\quad \frac{\tht W}W=\rho_0-2U .
\end{equation}
At level four these identities hold also in the variable $z$ with
$G_\gamma,H_\gamma,t_\gamma$ and $\partial_z=r\,d/dr$.
\end{lemma}
\begin{proof}
At level four,
$\partial\lambda=G^2\lambda(1-\lambda)$. The ratio is invariant on
$\Gamma_0(4)$ and regular on the $\lambda$-sphere. At $0,1$ in that
coordinate both sides vanish simply in the local slashes, and at the
pole of $\lambda$ both have simple poles by \eqref{eq:gamma}.
Its value at $q=0$ is one. Hence
$\partial H=-(1-H^2)G^2/2$. The latter formula holds at level three
by the same quotient argument on the $H$-sphere. At the cusps both
sides have simple zeros, and at $z_0$ both have pole order four in
$\tau-z_0$. At $q=0$ their leading terms are $-54q$. Differentiating
$t$ now gives $\partial t=tG^2H$ and the logarithmic derivatives
in \eqref{eq:pf} follow.

Away from the three exceptional values of $t$, local inverses of
the quotient map differ by elements of $\Gamma_0^+(L)$. Conversely
each element occurs by analytic continuation, since a point of
$\mathfrak H$ can be joined to its translate avoiding the discrete
orbits above the exceptional values. Thus $G,\tau G$ continue by
constant linear substitutions. Their $\tht$-Wronskian is
$G^2\tht\tau=1/(2\pi i H)$. Its logarithmic derivative is $\rho_0$,
so both functions satisfy $\tht^2 f=\rho_0\tht f+R(t)f$ with a
single-valued coefficient $R$. It is regular at ordinary points and
vanishes at $t=0$. At $1/\kappa$ the solutions are analytic in a square
root and $G$ is nonzero. Hence $(\tht^2G-\rho_0\tht G)/G$ grows at
most as $|t-1/\kappa|^{-3/2}$, allowing at most a simple pole.
At infinity in level three $\tht$ is a holomorphic multiple of
$(\tau-z_0)d/d\tau$, so $R$ is bounded. In level four use the
solution $(1-2\tau)G$, which at $\tau=\gamma z$ is $G_\gamma$.
Its leading power is $Q^{1/4}$ by \eqref{eq:gamma}, and $\tht$ is
a unit times $Q\,d/dQ$, again giving boundedness. Thus $R$ is a
constant multiple of $t/(1-\kappa t)$. The term $\mu t$ in
$G=1+\mu t+O(t^2)$ fixes the constant. Finally the chain rule gives
$\partial_z t_\gamma=t_\gamma G_\gamma^2 H_\gamma$, proving the
claim at the second cusp.
\end{proof}

\section{Eichler integrals and orders of vanishing}\label{sec:wronskian}

Fix $c\in\Q$, eventually allowed to depend on the bound for the primes.
The comparison with $y_p$ will be made by varying only the constant
term of two series. We first show that this variation preserves a
uniform bound for the orders of vanishing of polynomial combinations
of eight functions. At level four the bound concerns the sum of two
orders, with the same polynomials at both cusps.

Write
\[
 a(n)=\sum_{d\mid n}\chi(d)d^{-2},\quad
 b(n)=\sum_{d\mid n}\chi(n/d)d^{-2},\qquad
 F_\pm=\omega c+\sum_{n\ge1}\big(a(n)\pm b(n)/L\big)q^n.
\]
At level four define in addition
\begin{equation}\label{eq:localF}
 F_{\pm,\gamma}=-i\sum_{\substack{n\ge1\\n\ {\rm odd}}}
                     (\chi(n)\pm1)a(n)r^{n/2}.
\end{equation}
These are local primitives. Their relation to $F_\pm$ involves a
period polynomial. For $\sigma=+1,-1$ let
\[
 \Ic_\sigma=F_\sigma+\beta_\sigma\tau^2,\qquad
 \frac{2\beta_\sigma}{(2\pi i)^2}
     =\frac{\sigma}{L}[q^0]A_3
     =\begin{cases}-\sigma/16& (L=4),\\-\sigma/27&(L=3).\end{cases}
\]
In fact $n^2a(n)=b_3(n)$ and $n^2b(n)=a_3(n)$, by interchanging
divisors. Thus $\partial^2\Ic_\sigma=\sigma J_3^\sigma/L$.
For $g\in\Gamma_0^+(L)$, differentiation twice gives
$\partial^2(j_g\Ic_\sigma(g\tau))=(\partial^2\Ic_\sigma)|_3g$,
since $(g\tau)'=j_g^{-2}$ and the two terms in the first derivative
of $\Ic_\sigma$ cancel. The characters in \eqref{eq:fricke} now yield
\begin{equation}\label{eq:period}
 j_g\Ic_\sigma(g\tau)=\xi(g)^\sigma\Ic_\sigma(\tau)
                  +P_{\sigma,g}(\tau),\qquad \deg P_{\sigma,g}\le1 .
\end{equation}
At the second cusp, $\chi(n)=\sigma$ on the support in
\eqref{eq:localF}, and $n^2a(n)=\chi(n)a_3(n)$ for odd $n$.
Hence $\partial_z^2 F_{\sigma,\gamma}=(\sigma/4)J_3^\sigma|_3\gamma$
by \eqref{eq:secondJ}, including its zero constant term. Integration
gives
\begin{equation}\label{eq:period2}
 F_{\sigma,\gamma}(z)=2z\Ic_\sigma(\gamma z)+P_{\sigma,\gamma}(z),
                  \qquad \deg P_{\sigma,\gamma}\le1 .
\end{equation}

In either local variable write $G,H,W,U,\partial$ for the corresponding
functions and derivative. Define
\begin{equation}\label{eq:V}
 \begin{aligned}
 V_0(F)&=G^2F,\qquad V_1(F)=G^2(UF+\tfrac12W\partial F),\\
 V_2(F)&=G^2(U^2 F+UW\partial F+\tfrac12 W^2\partial^2 F),\\
 \mathcal V&=\big(V_0(F_+),V_1(F_+),V_2(F_+),
       HV_0(F_-),HV_1(F_-),HV_2(F_-),HG,H\tht G\big).
 \end{aligned}
\end{equation}
Substitution of $\tht U=\rho_0 U+\rho_1-U^2$ and
$\tht W=(\rho_0-2U)W$ gives
\begin{equation}\label{eq:tri}
 \tht V_0=2V_1,\qquad
 \tht^2 V_0=2V_2+\rho_0\tht V_0+2\rho_1 V_0 .
\end{equation}
In particular the numerators in the last two coefficients are
$32t,8t$ at level four and $54t,12t$ at level three.
Write $\mathcal V_\gamma$ for \eqref{eq:V} using the second expansions.
By \eqref{eq:gamma}, $W_\gamma=-1/(2g_0^2 h_0)$ and
$U_\gamma=W_\gamma\partial_z G_\gamma/G_\gamma$ are regular in $Q$.
The two primitives in \eqref{eq:localF} are $i r^{1/2}$ and $i r^{3/2}$
times rational series in $Q$, respectively. It follows that
$r^{1/2}\mathcal V_\gamma/i$ is a vector in $\Q[[Q]]^8$.
The outer factor $H$ in the second triple makes the two initial
orders equal.

Let $A\ge1$ be an integer, $D_0=A-1$ and $N=8A$. Take a nonzero row
$\mathbf f\in\C[t]^8$ of polynomials of degrees at most $D_0$. Denote
the scalar product with the vector in \eqref{eq:V} by $R_0$ and put
$R_1=\mathbf f(t_\gamma)\cdot\mathcal V_\gamma$ at level four.
Write
\[
 m_0=\ord_q R_0,\qquad
 m_1=\ord_Q\big(Q^{D_0}r^{1/2}R_1/i\big)
       \quad(L=4),\qquad m_1=0\quad(L=3).
\]

\begin{proposition}\label{prop:zero}
Each of the indicated local expressions is nonzero and
$m_0+m_1\le8D_0+O(1)$, uniformly in $\mathbf f$, $A$ and $c$.
\end{proposition}
\begin{proof}
By \eqref{eq:tri} there are operators $T_+,T_-,T_0$ in $\tht$ of
orders at most $2,2,1$, respectively, over $\C(t)$, such that
\[
 R_0=T_+(G^2F_+)+H T_-(G^2F_-)+H T_0(G).
\]
At least one operator is nonzero since the substitutions are triangular
with nonzero diagonal. All coefficients are regular at zero, have
bounded pole order at $1/\kappa$, and grow at infinity as
$O(|t|^{D_0})$. The second expression has the same operators on the
local functions. Consider the space of germs at an ordinary point
spanned by the two spaces and the two vectors
\begin{equation}\label{eq:germs}
 \begin{gathered}
 S_+=T_+(G^2\langle1,\tau,\tau^2\rangle),\qquad
 S_-=H T_-(G^2\langle1,\tau,\tau^2\rangle),\\
 R^{(j)}=T_+(G^2\tau^j\Ic_+)+H T_-(G^2\tau^j\Ic_-)
              +H T_0(\tau^j G),\quad j=0,1 .
 \end{gathered}
\end{equation}
Here brackets denote complex linear span. The dimension is at most
eight. Continuation commutes with the operators since their coefficients
are rational in $t$. In $S_+$ the quadratics transform by
$P(\tau)\mapsto j_g^2P(g\tau)$ times $\xi^2$, and in $S_-$ by the
same substitution times $\xi^4$. Modulo $S_++S_-$ the three terms of
$R^{(j)}$ transform with the common multiplier $\xi^3$ and the linear
forms $j_g$ for $j=0$ and $a\tau+b$ for $j=1$. Indeed in the second
term the factors are $\xi^2$ from $H$, $\xi^2$ from $G^2$ and
$\xi^{-1}$ from \eqref{eq:period}. The polynomial errors are
$j_g P_{\sigma,g}$ or $(a\tau+b)P_{\sigma,g}$ inside the
quadratic spaces. Thus the space is stable.

The germ $R_0$ lies in this space by the quadratic correction.
For $R_1$, write $\tau=\gamma z$ and $\ell=1/(2z)=1-2\tau$.
We have $G_\gamma=\ell G$ and
$G_\gamma^2 F_{\sigma,\gamma}
=G^2(\ell\Ic_\sigma+\ell^2 P_{\sigma,\gamma}(z))$.
The last polynomial after multiplication by $\ell^2$ has degree at
most two in $\tau$. Thus $R_1$ has the same description, with common
linear factor $\ell$ in place of $1$ in the terms involving
$\Ic_\pm$ and $G$.

We verify nonvanishing before estimating the orders. The space of
quadratics with the indicated substitution is irreducible, also after
either character twist. Successive translation differences of a
nonzero polynomial give a nonzero constant. Inversion by $W_L$ then
gives a nonzero multiple of $\tau^2$, and translation differences
supply $\tau$. A nonzero operator of order at most two cannot annihilate
three independent analytic functions, since at a point where its leading
coefficient is regular and nonzero the equation determines all higher
Taylor coefficients from at most two initial data. Thus for $T_\pm\ne0$
its invariant kernel on the corresponding space is zero. The two
images are disjoint. Indeed on $1,\tau,\tau^2$ the untwisted inversion
sends them to $L\tau^2,-\tau,1/L$, of trace $-1$. The twists give
opposite traces, whereas a nonzero intersection of irreducible images
would identify the two representations.

If a local expression vanished, continue it with a common linear
factor of nonzero slope, using $W_L$ if the factor is constant.
At the first cusp the resulting identity is polynomial in $\tau$
over periodic germs. Its coefficients vanish separately, by translating
through the integers. Since $\tht\tau=W/(2\pi i)$ is periodic, every
derivative falling on a power of $\tau$ lowers its degree. The coefficient
of $\tau^3$ divided by the slope is therefore
\[
 \beta_+ T_+(G^2)+\beta_- H T_-(G^2).
\]
Both $\beta_\pm$ are nonzero. Disjointness and injectivity imply
$T_+=T_-=0$. A linear factor of nonzero slope and its translates span
$\langle1,\tau\rangle$, so $T_0$ would annihilate both $G,\tau G$,
forcing $T_0=0$ by the same initial data argument. This contradiction
proves nonvanishing.

Let $\mathcal W$ be the $\tht$-Wronskian of a basis of the space
\eqref{eq:germs}, of dimension $s\le8$. At an ordinary nonzero
point one may successively eliminate equal initial Taylor terms to
give a basis of distinct orders. The initial determinant of derivatives
is then a Vandermonde determinant in these orders, since falling
factorials are monic. Hence $\mathcal W$ is nonzero. The continuation
of $\mathcal W$ is by the determinant character. Translation acts
unipotently on the quadratic spaces and their linear quotient, and
$W_L^4=I$. As these elements generate $\Gamma_0^+(L)$, the fourth
power of $\mathcal W$ is single-valued.

At $1/\kappa$ only a bounded number of derivatives in a square root
coordinate occur, so the pole order is bounded independently of $A$.
At $t=0$ the functions have at most polynomial growth in $\log q$,
preserved by $\tht$. In a basis beginning with $R_0$ its derivatives
have order at least $m_0$. At infinity for $L=3$ the point $z_0$ is
interior, $\tht$ preserves holomorphy there, and the factor $H$
has a fixed pole. Each column is consequently
$O(|t|^{D_0+O(1)})$ there, including all derivatives in the determinant.

For $L=4$ the other cusp permits a separate choice of basis beginning
with $R_1$, changing the determinant by a constant. In
\eqref{eq:germs}, $G^2\tau^j$ for $0\le j\le2$ becomes $G_\gamma^2$
times a polynomial of degree at most two in $z$, since
$\tau=(2z-1)/(4z)$. For the terms with $\Ic_\sigma$ use
\eqref{eq:period2}, which introduces a further divisor $2z$ and a
linear polynomial. Thus all entries are
$O(|Q|^{-D_0-O(1)}(1+|\log Q|)^{O(1)})$ by \eqref{eq:gamma},
and in the distinguished column the exponent is
$m_1-D_0-1/4$. These bounds hold on sectors and are preserved by
$\tht$. A single-valued function bounded by a power times a power of
a logarithm has no Laurent terms of strictly smaller order, by the
Cauchy integral on shrinking circles. It follows that $\mathcal W^4$
is meromorphic on the sphere with order at least $4m_0$ at zero and
pole order at most $4sD_0-4m_1+O(1)$ at infinity. There are no other
possible poles besides $1/\kappa$. Comparing the divisor degrees gives
the result.
\end{proof}

To construct the determinant, write $c=a_c/b_c$ in lowest terms, $b_c>0$. We multiply the six
columns of the two triples in $\mathcal V$ by $b_c$ and leave the
last two unchanged, writing $\widehat{\mathcal V}$ for the resulting
vector at either cusp. At the first cusp the constant term of each
scaled primitive is $\omega a_c$, while at either cusp its coefficients
of positive order are multiplied by $b_c$.
This will retain the height explicitly in the archimedean
estimate. Define
\[
 M_a=P^{D_0-a} B^a=P^{D_0}t^a\quad(0\le a\le D_0),\qquad
 \mathcal C=
 \begin{cases}
 P^{10}(P-64B)^{10}=G^{80}H^{20}&(L=4),\\
 G^{60}H^{10}&(L=3).
 \end{cases}
\]
Use $A=3(j+1)$, $j\ge1$, at level four and arbitrary $A\ge2$ at
level three. For $N=8A$, form a matrix with $N$ columns, taking
the coefficients in increasing order, beginning at order zero.
For each order the row consists of the corresponding coefficients
of the following vectors, concatenated for $0\le a\le D_0$.
\begin{equation}\label{eq:matrix}
 \begin{array}{ll}
 q\text{-expansion}& M_a\mathcal C\,\widehat{\mathcal V},\\[2mm]
 Q\text{-expansion }(L=4)&
 16^{D_0}M_{a,\gamma}\,
 \dfrac{\mathcal C_\gamma}{(1024Q)^{10}}\,
 \dfrac{r^{1/2}}{i}\widehat{\mathcal V}_\gamma .
 \end{array}
\end{equation}
At the second cusp $P_\gamma/Q$ has constant $256$ and
$P_\gamma-64B_\gamma$ has constant $4$. Relative to the two
expressions in Proposition~\ref{prop:zero}, the row operations on
each initial interval amount to multiplication by a common series
with nonzero constant. They are invertible over $\Q$, as are the
column scalings.

Let $\rho=13/50$ at level four and $\rho=0$ at level three. With a
sufficiently large absolute integer $C$, take the first
$\lfloor(1-\rho)N\rfloor+C$ rows at the first cusp and, at level
four, the first $\lfloor\rho N\rfloor+C$ at the second. A dependence
would contradict Proposition~\ref{prop:zero}. Choose a nonzero maximal
minor $\Det$ after the operations in \eqref{eq:matrix}. Its row
counts satisfy
\begin{equation}\label{eq:split}
 N_0=(1-\rho)N+O(1),\qquad N_1=\rho N+O(1),\qquad N_0+N_1=N ,
\end{equation}
with only $O(1)$ omissions in each initial interval. For $L=3$ take
$N_1=0$. We use this same rational determinant at all places.

We give the coefficient bounds for the fixed factors of
\eqref{eq:matrix}. Removing the monomials and $16^{D_0}$, the
coefficients through order $O(N)$ are bounded by $(N+1)^{O(1)}$,
times $e^{h(c)}$ for the six groups containing a primitive. Indeed,
$U=\partial G/(G^3H)$ and $W=1/(G^2H)$. In \eqref{eq:V} the worst
negative powers after multiplication by $G^2$ are $G^{-4}H^{-2}$.
At level four each remaining positive power of $H$ uses at most
two inverse powers of $G$ by \eqref{eq:coord4} and its slash.
At level three each uses three by \eqref{eq:coord3}. The powers
in $\mathcal C$ therefore suffice even with the additional $H$.
After the fixed shifts what remains consists of fixed products of
theta series, Eisenstein series of weight three, their derivatives,
and at most one primitive or derivative thereof. Their coefficients
are polynomially bounded by counting lattice points in a box of side
$O(\sqrt n+1)$ and bounding divisor sums term by term. Convolution of
a fixed number of such series preserves this property. All denominators
apart from the inverse divisor squares involve only bounded powers of
$2,3$. At level four $P,B$ are integral at the first cusp, since
$16B=\vartheta_2(2\tau)^4\vartheta_4(2\tau)^4$, and
\begin{equation}\label{eq:16M}
 16^{D_0} M_{a,\gamma}
 =(-1)^a4096^{D_0-a}Q^{D_0-a}g_0^{4(D_0-a)}b_0^a .
\end{equation}
At level three $P,B$ are integral by \eqref{eq:eta3}. Thus these
growing powers introduce no further denominators.

\section{The weight norm and the expansion at the cusp \texorpdfstring{$1/2$}{1/2}}\label{sec:norm}

We estimate the size of $\Det$ in two steps. Over $\C$ we change the
polynomial basis separately for each of the eight functions, so that
the forms of large weight have a prescribed order at infinity. At the
prime two, the second expansion at level four admits a description
in terms of just two fixed series. This reduces the upper bound for
the contribution from the odd primes substantially.

\subsection{Archimedean estimates}
Consider first level four, where $D_0=3j+2$ and $N=24(j+1)$. Write $Y=P-16B$.
The change from homogeneous monomials of degree $D_0$ in $P,B$ to
those in $Y,B$ has determinant one. Replace this second list by
\[
 Y^{2-i}B^i\,Y^{3(j-h)}(PB^2)^h,\qquad
        0\le h\le j,\quad 0\le i\le2 .
\]
Since $P=Y+16B$, the highest power of $B$ in each expression is
$3h+i$ with coefficient $16^h$. These degrees range from $0$ to
$3j+2$ once each, so the absolute determinant of the change over
all eight groups is $16^{12j(j+1)}$. For fixed $i$ replace the
factor $Y^{3(j-h)}(PB^2)^h$ by
\begin{equation}\label{eq:arch4basis}
 \Ek_{12(j-h)}(2\tau)\Delta(2\tau)^h .
\end{equation}
By \eqref{eq:forms4} both lists in the variable $2\tau$ have weight
$12j$ on the full group. They have respective orders $0,\ldots,j$
and leading coefficients one. The bound following \eqref{eq:Delta}
shows that the first $j+1$ coefficients determine a form, so both
lists are bases and the change has determinant one. The same change
works on the second expansion, since \eqref{eq:arch4basis} slashes
to the identical expression at $2z$. The fixed factors $Y^{2-i}B^i$
at both cusps have nonnegative orders and polynomial coefficient
bounds.

For a variable $z'$ in the level-one region of \S\ref{sec:curves}
let $y=\Im z'$ and $w=2\pi y\ge\pi\sqrt3>5.44$. For every nonzero
lattice vector we have $|mz'+n|^2\ge m^2+n^2-|mn|$, which is at
least both $1$ and $(m^2+n^2)/2$. Thus $|\Ek_k(z')|\ll1$ uniformly
in the weights used here, by the sum of inverse fourth powers.
By \eqref{eq:Delta},
\[
 \log|\Delta(z')|\le-w+\frac{24e^{-w}}{1-e^{-w}}\le-w+25e^{-w}.
\]
For $0<v\le1$ put
\[
 \mathcal T_4(v)=\sup_{w\ge5.44}
 \{25v e^{-w}+6(1+\log(wv/6)-wv/6)\}.
\]
The norm $y^{k/2}|f(z')|$ is invariant for a form of weight $k$
and a character of absolute value one, since the ordinate transforms
by $|j_g|^{-2}$. For $1\le h\le j$, comparison with the maximum of
$y^{6j}e^{-2\pi h y}$ on $y>0$ therefore gives on all of $\mathfrak H$
\[
 y^{6j}|\Ek_{12(j-h)}(z')\Delta(z')^h|
 \ll e^{j\mathcal T_4(h/j)}\left(\frac{3j}{\pi e h}\right)^{6j}.
\]
To estimate the coefficient of order $m>0$ in $e^{2\pi iz'}$, multiply
by $e^{2\pi my}$ and take $y=3j/(\pi m)$. Cauchy's formula gives
the upper bound $O(e^{j\mathcal T_4(h/j)}(m/h)^{6j})$. For a row of order
$m$ in $q$ we may replace $m$ by $m/2$, and in $Q$ by $m$, according
to the arguments $2\tau$ and $2z$. The bounds increase with $m$,
so the convolutions in \eqref{eq:matrix} only multiply them by a
polynomial in $N$ and, in the six indicated groups, by $e^{h(c)}$,
besides the explicit $16^{D_0}$ at the second cusp. For the $24$
columns with $h=0$, Cauchy's formula on the fixed line $\Im z'=1$
gives $\exp(O(N))$ for the large modular factor, by the same lattice
estimate after translation.

Here is a finite rational bound for the mean of $\mathcal T_4$. Put
$E^{[45]}(x)=\sum_{m=0}^{45}x^m/m!$, $t_i=1/E^{[45]}(i/25)$
and $x_+=\max(x,0)$. For $v_r=r/200$, $1\le r\le200$, set
\begin{equation}\label{eq:grid4}
 U_{4,r}=\max\left(25t_{350},\
       \max_{136\le i<350}
       \{25v_rt_i-3(1-v_r(i+1)/150)_+^2\}\right).
\end{equation}
Then $\mathcal T_4(v)\le U_{4,r}$ for $v_{r-1}<v\le v_r$, with $v_0=0$.
Indeed $6(1+\log x-x)\le-3(1-x)_+^2$ by the series for
$\log(1-(1-x))$ below one and $\log x\le x-1$ above one.
On $[i/25,(i+1)/25]$ use the left endpoint for the exponential and
the right endpoint for $wv$. For $w\ge14$ the logarithmic term is
nonpositive. The following sum, evaluated together with the level-three
sum below, gives
\begin{equation}\label{eq:mean4}
 \limsup_{j\to\infty}\frac1j\sum_{h=1}^j \mathcal T_4(h/j)
 \le\frac1{200}\sum_{r=1}^{200}U_{4,r}<\frac{91}{10000}.
\end{equation}
The first inequality follows by counting the $h/j$ in each of the
fixed intervals.

In any nonzero determinant term all rows paired with $h>0$ have
positive order. The sum of the logarithms of their orders is at most
$\log(N_0!N_1!)+O(\log N)$ by the bounded number of omissions. The
halving of the first orders subtracts $N_0\log2+O(1)$, and the sum
of the column logarithms $\log h$ is $24\log(j!)$. There are $6A$
columns involving $c$. Including the determinant of the basis change
and $\log(N!)=O(N\log N)$ for the number of terms, we obtain
\begin{equation}\label{eq:arch4}
 \begin{aligned}
 \log|\Det|\le{}&
  6j\{\log(N_0!N_1!)-N_0\log2-24\log(j!)\}\\
 &+24j^2\frac{91}{10000}
    +(N_1D_0-12j(j+1))\log16
    +\tfrac34Nh(c)+o(N^2).
 \end{aligned}
\end{equation}
All error terms are uniform in $c$, since its contribution was
extracted separately from the six groups.

At level three, for $d=D_0-a$ replace $P^d B^a$ by $Y_d B^a$, where
\[
 Y_0=1,\qquad
 Y_d=\frac{\Ek_{6d}(\tau)+(-1)^d3^{3d}\Ek_{6d}(3\tau)}
                {1+(-1)^d3^{3d}}\quad(d>0).
\]
The Fricke slash interchanges $\Ek_{6d}(\tau)$ and
$3^{3d}\Ek_{6d}(3\tau)$. Thus $Y_d$ has eigenvalue $(-1)^d$,
the same as $P^d$. By the polynomial description at level three all
$Y_d B^a$ belong to the span of the $M_a$. Initial terms $q^a$
give determinant one.

In every $\Gamma_0^+(3)$-orbit we may arrange that
$|\Re\tau|\le1/2$, $|\tau|\ge1/\sqrt3$. Indeed translate and apply
$W_3$ whenever this increases the ordinate. There are only finitely
many lower factors of bounded modulus at a given point, as is seen
in the two cosets of $\Gamma_0(3)$. In this region
$y=\Im\tau\ge1/(2\sqrt3)$. For $(m,n)\ne(0,0)$ both
$|3m\tau+n|$ and $\sqrt3|m\tau+n|$ are at least one. For $|m|\ge2$
this follows from the ordinate. For $|m|=1$ use
$|3\tau+n|^2\ge3-3|n|+n^2\ge1$ and the fact that zero is a nearest
integer to $\Re\tau$. Each squared length also dominates a constant
times $m^2+n^2$, by bounding $m$ from the imaginary part and then
$n$ from the real part. The factor $3^{-3d}$ available for the
first Eisenstein series scales its lengths by $\sqrt3$. Comparison
with the sum of fourth inverse powers gives $|Y_d|\ll1$ uniformly.

Set $w=2\pi y\ge\pi/\sqrt3>1.8$ and $v=e^{-w}<1/6$. We claim that
\begin{equation}\label{eq:Z}
 \log|B|\le-w+Z(v),\qquad
 Z(v)=6\left(v-\frac32v^2+\frac{v^3}3+
               \frac{v^3}{1-v}+\frac{v^3}{1-v^3}\right).
\end{equation}
In \eqref{eq:eta3} keep $(1-q)(1-q^2)$ together. The logarithm of
its squared modulus is the sum of the logarithms of
$1+v^2-2vx$ and $(1+v^2)^2-4v^2x^2$, where $x=\cos(\arg q)$.
It is concave on $[-1,1]$ and its derivative at $-1$ is
$-2v/(1+v)^2+8v^2/(1-v^2)^2\le0$ since $(1-v)^2\ge4v$.
The product has modulus at most $(1+v)(1-v^2)$. Using
$\log(1+v)\le v-v^2/2+v^3/3$, $\log(1-v^2)\le-v^2$ and the two
geometric tails proves \eqref{eq:Z}.

Define
\[
 \mathcal T_3(z)=\sup_{w\ge1.8}
       \{zZ(e^{-w})+3(1+\log(wz/3)-wz/3)\}\qquad(0<z\le1).
\]
For $a>0$ comparison with the maximum of $y^{3D_0}e^{-2\pi ay}$
bounds the invariant norm on $\mathfrak H$ by
\[
 y^{3D_0}|Y_{D_0-a}B^a|\ll
 e^{D_0 \mathcal T_3(a/D_0)}\left(\frac{3D_0}{2\pi e a}\right)^{3D_0}.
\]
Cauchy's formula at $y=3D_0/(2\pi m)$ now gives
\[
 |[q^m]Y_{D_0-a}B^a|
 \ll e^{D_0 \mathcal T_3(a/D_0)}(m/a)^{3D_0}\qquad(m,a>0).
\]
For $a=0$ the line $y=1$ gives $\exp(O(N))$ for the eight columns.
In this case all orders are in $q$, and every positive $a$ occurs
eight times. Therefore
\begin{equation}\label{eq:arch3}
 \begin{aligned}
 \log|\Det|\le{}&3D_0\big(\log(N!)-8\log(D_0!)\big)
      +8D_0\sum_{a=1}^{D_0}\mathcal T_3(a/D_0)\\
      &+\tfrac34Nh(c)+O(N\log N).
 \end{aligned}
\end{equation}
Here the fixed factors in \eqref{eq:matrix} contribute the height
term and polynomial factors, and the bounded omissions alter the
sum of the row logarithms by $O(\log N)$.

We now bound the mean of $\mathcal T_3$ and evaluate the rational upper
sums for both levels. Put $D=10^7$, $\lceil x\rceil_D=\lceil Dx\rceil/D$, and for
$36\le i\le260$ let
\[
 v_i'=\left\lceil1/E^{[45]}(i/20)\right\rceil_D,\qquad
 z_i=\lceil Z(v_i')\rceil_D .
\]
For $(r-1)/100<z\le r/100$, $1\le r\le100$, we have
\begin{equation}\label{eq:grid3}
 \mathcal T_3(z)\le U_{3,r}:=
 \max\left(z_{260},\
 \max_{36\le i<260}\left\{\frac{r z_i}{100}-
      3\sum_{k=2}^6\frac{(1-r(i+1)/6000)_+^k}{k}\right\}\right).
\end{equation}
Indeed $v_i'\le v_{36}'<1/6$ by the positive Taylor sum, and $Z$
is increasing on $[0,1/6]$ since $1-3v+v^2>0$ there and the two
tails increase. The upper endpoint of $[i/20,(i+1)/20]$ gives the
upper bound on $wz/3$. When this argument is at most one, retaining
terms through degree six in the logarithm gives an upper bound.
Above one we use zero for $1+\log x-x$. The term $z_{260}$ covers
$w\ge13$.

We give intermediate integers for both finite sums. In each row of
the table let $m=200$ for $L=4$ and $m=100$ for $L=3$. The entries
are the sums of $\lceil D U_{L,r}\rceil$ in consecutive groups of
$m/5$ indices.
\[
 \begin{array}{c|rrrrr|r}
 L & 1 & 2 & 3 & 4 & 5 &\text{sum}\\ \hline
 4&8320&8320&70813&1850386&16068796&18006635\\
 3&2760&62016&2216621&17068063&66556508&85905968
 \end{array}
\]
For clarity, the following rational algorithm reproduces the table.
For a grid of denominator $a$ equal to $25$ or $20$, start at
$w_{45}=1$ and successively put
$w_{k-1}=1+iw_k/(ak)$ for $k=45,\ldots,1$. Then $1/w_0$ is the
required reciprocal at $i/a$. At level three round this up, apply
\eqref{eq:Z} and round up again, each time to a multiple of $1/D$.
For each $r$ initialize the maximum to the first entry in
\eqref{eq:grid4} or \eqref{eq:grid3}. For each indicated $i$ replace
the maximum $a_1/b_1$ by the expression $a_2/b_2$ inside braces if
$a_2 b_1>a_1 b_2$, keeping denominators positive. Accumulate
$\lfloor(Da_1+b_1-1)/b_1\rfloor$ for the final maximum, with integer
numerators and denominators. Dividing the two totals by $mD$ proves
\eqref{eq:mean4} and the bound $43/500$ at level three. Summing the
unrounded maxima in \eqref{eq:grid3} gives more precisely
\[
 \frac1{100}\sum_{r=1}^{100} U_{3,r}
  =\frac{200401351429044745344941}{2332800000000000000000000}
  <\frac{43}{500}.
\]
The bounds for the limiting means follow in both cases since each
interval contains its length times the number of sample points, up
to an error of one.

\subsection{Expansion at the cusp \texorpdfstring{$1/2$}{1/2} and combined upper bounds}
Return to the original columns of \eqref{eq:matrix} at level four.
Formula \eqref{eq:16M} alone supplies a power of two for each column
used at the second cusp. The differential equation gives a stronger
divisibility statement for every minor of this block.

\begin{proposition}\label{prop:two}
At level four,
\[
 v_2(\Det)\ge3N_1^2-O(N\log(2N)).
\]
\end{proposition}
\begin{proof}
Work entirely at the second cusp. Put
$x=1/t_\gamma=-4096Q g_0^4/b_0$ and suppress the subscript $\gamma$
on $G,H,t$. The series
\[
 R_+(x)=G F_{+,\gamma}/H,\qquad R_-(x)=G F_{-,\gamma}
\]
belong to $x\Q[[x]]$ by \eqref{eq:gamma} and \eqref{eq:localF},
since $x$ has a nonzero linear coefficient in $Q$. For
$\mathscr L_\nu=\tht^2-64t(\tht+\nu)^2$ one has
\begin{equation}\label{eq:conj}
 \mathscr L_{1/4}(GF)=G^{-3}\partial_z^2F,\qquad
 \mathscr L_{1/4}(HY)=H\mathscr L_{3/4}Y.
\end{equation}
In the first formula the coefficient of $F$ vanishes by \eqref{eq:pf},
that of $\partial_z F$ vanishes by $2U+\tht W/W=\rho_0$, and the
remaining coefficient is $(1-64t)GW^2=G^{-3}$.
For the second formula conjugate $\tht$ by $H$, replacing it by
$\tht-\rho_0$ and using $\tht\rho_0=32t/(1-64t)^2$.
The polynomial description in weight three at level four gives
$J_3^+=-G^3H/4$ and $J_3^-=-G^3/4$ in the corresponding slashes,
by their eigenvalues and first constant terms. The second derivatives
in \eqref{eq:period2} therefore give
\[
 \mathscr L_{3/4}R_+=-1/16,\qquad
 \mathscr L_{1/4}R_-=1/16 .
\]
In particular there is no additional constant to integrate at this
cusp.

Set $\nu_+=3/4$, $\nu_-=1/4$ and
$R_\sigma=\sum_{n\ge1}r_{\sigma,n}x^n$, $\sigma=\pm1$.
Since $\tht=-x\,d/dx$, the coefficient of $x^{n-1}$ coming from
the second term of $\mathscr L_\nu x^n$ is $-64(n-\nu)^2$. Hence
\[
 r_{\sigma,1}=\frac{\sigma}{1024(1-\nu_\sigma)^2},\qquad
 r_{\sigma,n+1}=\frac{n^2}{64(n+1-\nu_\sigma)^2}\,r_{\sigma,n}.
\]
The first two initial values are $1/64,-1/576$. Each step adds
$2v_2(n)-2$ to the valuation. Counting the multiples of $2^j$ in a
factorial gives $v_2(m!)=\sum_{j\ge1}\lfloor m/2^j\rfloor=m-s_2(m)$
by the binary expansion, where $s_2$ denotes the sum of binary digits.
Consequently
\begin{equation}\label{eq:binary}
 v_2(r_{\sigma,n})=-6-2s_2(n-1).
\end{equation}

To describe the derivatives, write $A_x=x-64$, so
$\rho_0=32/A_x$ and $\rho_1=4/A_x$. In the ordered pair
$(HG,H\tht G)$ the derivative of a combination with coefficients
$(a,b)$ has coefficients
\[
 (\tht a-\rho_0 a+\rho_1 b,\ a+\tht b).
\]
If $H$ is placed outside the derivative, the operator is
$H\tht H^{-1}=\tht+\rho_0$ and the pair becomes
$(\tht a+\rho_1 b,\ a+\tht b+\rho_0 b)$.
The initial pairs are $(R_+,0),(R_-,0)$, since
$G^2F_{+,\gamma}=HG R_+$ and $HG^2F_{-,\gamma}=HG R_-$.
By \eqref{eq:tri} we need at most two differentiations, or one
differentiation followed by multiplication by $\rho_0$. Thus $A_x^2$
clears all the rational denominators in $x$ in the coefficients of
the two fixed series. After clearing, only integer polynomials,
$\tht$-derivatives of $R_\sigma$ and division by two occur.
By \eqref{eq:binary} the coefficients through degree $O(N)$ have
valuation at least $-O(\log(2N))$. The extra multiplier $b_c$ is
integral.

Put
\[
 Z_0=\frac{r^{1/2}}i HG,\qquad Z_1=\frac{r^{1/2}}i H\tht G,\qquad
 \mathcal U=(16 B_\gamma)^{D_0}
       \frac{\mathcal C_\gamma}{(1024Q)^{10}}(x-64)^{-2}.
\]
Their coefficients in $Q$ have valuations bounded below by a fixed
constant. Indeed $16 B_\gamma=-b_0$,
$(P_\gamma-64B_\gamma)/4=64Q g_0^4+b_0$ and $x/64\in Q\Z_2[[Q]]$.
Also $Z_0=-h_0g_0/2$ and
$Z_1=Z_0 W_\gamma(1/2+\partial_z g_0/g_0)$.
As $M_{a,\gamma}=B_\gamma^{D_0}x^{D_0-a}$, every column on the
second set of rows is a linear combination of the coefficient vectors
of
\[
                 \mathcal U Z_i x^n,\qquad i=0,1,\quad n\ge0 ,
\]
with coefficients of valuation at least $-O(\log(2N))$. The shifts
$D_0-a$ are nonnegative and only $n$ up to the largest selected row
order enter. Each vector has valuation at least $12n-O(1)$ since
$x\in4096Q\Z_2[[Q]]$.

Expand an $N_1$-row square minor by multilinearity in its columns.
In every nonzero term the pairs $(i,n)$ are distinct. The minimum
sum of their $n$'s is $\lfloor(N_1-1)^2/4\rfloor$ by taking
$0,0,1,1,\ldots$ in order. Thus each such minor has valuation at
least $3N_1^2-O(N\log(2N))$. At the first cusp the inverse divisor
squares and the fixed factors give valuation at least $-O(\log(2N))$
per entry. Laplace expansion along the second set of rows proves the
proposition, independently of which rows were omitted.
\end{proof}

We now combine the archimedean estimates with Proposition~\ref{prop:two}.
Put $\mathcal B_4=\{2\}$ and $\mathcal B_3=\{2,3\}$.
At level three the entries at both indicated primes have valuation
at least $-O(\log(2N))$ by \eqref{eq:eta3} and the coefficient
description following \eqref{eq:split}. We obtain
\begin{equation}\label{eq:upper}
 \log|\Det|-\sum_{p\in\mathcal B_L}v_p(\Det)\log p
 \le C_L^*N^2+\tfrac34Nh(c)+o(N^2),\qquad
 C_4^*=\frac{519}{1250},\quad C_3^*=\frac{791}{1000}.
\end{equation}
Indeed $\log(n!)=n\log n-n+O(\log(2n))$ by bounding the sum with
integrals. In \eqref{eq:arch4} the factorials and the halving of
the first orders contribute, after division by $N^2$,
\[
 \tfrac14\{\log12+(1-\rho)\log(1-\rho)+\rho\log(2\rho)\}+o(1).
\]
The mean contributes at most $(91/10000)/24+o(1)$ and the two
determinant factors contribute $(\rho/8-1/48)\log16+o(1)$.
After subtraction of the contribution at two from
Proposition~\ref{prop:two}, the resulting coefficient at $\rho=13/50$
satisfies
\[
 \begin{aligned}
 &\frac18\left(2\log12-\frac23\log2+\frac{91}{30000}+\rho\log16\right)
   -3\rho^2\log2\\
 &\hspace{12mm}+\frac14\big((1-\rho)\log(1-\rho)+\rho\log(2\rho)\big)
 <\frac{415173}{10^6}<C_4^* .
 \end{aligned}
\]
At level three \eqref{eq:arch3} gives
$(3\log8+43/500)/8<790541/10^6<C_3^*$.
For rational verification of the strict inequalities, with
$y=(x-1)/(x+1)$ use
\[
 \left|\log x-2\sum_{k=0}^{119}\frac{y^{2k+1}}{2k+1}\right|
 \le\frac{2|y|^{241}}{241(1-y^2)}.
\]
This follows by integrating the geometric series for $2/(1-y^2)$.
The choice of the proportion $\rho$ will also enter the polynomial
rank bound through the number of rows available at each cusp.

\section{Reduction modulo primes and elementary divisors}\label{sec:local}

We return to \eqref{eq:matrix} over $\Z_{(p)}$ for $p>3$. The
coefficient rows of small order are integral and, when the prescribed
constant term agrees modulo $p$, their rank is bounded by the dimension
of a space of polynomials in $t$. Rows of larger order may contain
denominators divisible by $p$. We compare the two parts by working
with the elementary divisors of the entire matrix.

Let $k=p-2$. For each level we use a form of weight $p-1$ lifting the Hasse
invariant, given by
\begin{equation}\label{eq:hasse}
 \mathcal H_p=
 \begin{cases}
 \Ek_{p-1}(2\tau)&(L=4),\\[1mm]
 \big(\Ek_{p-1}(\tau)+\sigma\,3^{(p-1)/2}\Ek_{p-1}(3\tau)\big)/2
       &(L=3),
 \end{cases}
\end{equation}
where $\sigma=1$ for $L=4$ and $\sigma=(3/p)$ for $L=3$.
The Fricke eigenvalue is $\sigma$ by the transformation of the two
level-one arguments. At the first cusp $\mathcal H_p\equiv1\pmod p$
by \eqref{eq:eisone}, since $3^{(p-1)/2}\equiv(3/p)\pmod p$.
At the second cusp in level four its slash is $\Ek_{p-1}(2z)$,
so is also one modulo $p$.

By the description on the two curves we may write
\begin{equation}\label{eq:polforms}
 \begin{aligned}
 J_k^\sigma&=G^k H^\delta P_\sigma(t),&
 J_k^{-\sigma}&=G^k H^{1-\delta}P_{-\sigma}(t),\\
 \mathcal H_p&=G^{p-1}H^{\delta'}h_p(t),&
 \delta,\delta'&\in\{0,1\}.
 \end{aligned}
\end{equation}
The polynomials $P_{\pm\sigma}$ have degree at most $\lfloor k/\eta\rfloor$
and $h_p$ degree at most $\lfloor(p-1)/\eta\rfloor$. They have
$p$-integral coefficients. Indeed $G,H$ have constant one, $t=q+O(q^2)$,
and all three series are $p$-integral by \eqref{eq:coord4} and
\eqref{eq:coord3}. The left sides are integral by \eqref{eq:lattice},
the Bernoulli recurrence and \eqref{eq:bernp}. Solving for successive
polynomial coefficients at $q=0$ is triangular with diagonal one.
In particular $h_p(0)\equiv1\pmod p$.

The exponents are fixed by
\[
 (-i)^{p-2}(-1)^\delta=-i\sigma,\qquad
 (-i)^{p-1}(-1)^{\delta'}=\sigma,\qquad \delta=1-\delta'.
\]
At level four $\delta'\equiv(p-1)/2\pmod2$. At level three
$(-1)^{\delta'}=(-1)^{(p-1)/2}(3/p)=(p/3)$.
For clarity the correspondence at level three is
\[
 \begin{array}{c|c|cc|c}
 p\bmod12 & \sigma & F_+ & F_- &(\delta,\delta')\\ \hline
 1 & 1 & J_k^+&J_k^-&(1,0)\\
 5 &-1 & J_k^-&J_k^+&(0,1)\\
 7 &-1 & J_k^-&J_k^+&(1,0)\\
 11& 1 & J_k^+&J_k^-&(0,1)
 \end{array}
\]
The interchange of the Fricke eigenspaces depends on $p\bmod12$,
whereas the remaining exponent of $H$ depends on $p\bmod3$.

Call a selected row of \eqref{eq:matrix} of order $m$ an initial row
for $p$ if $m<p$ in the $q$-expansion or $4m<p$ in the $Q$-expansion.
Denote their number by $n_e$ and set $\ell_p=N-n_e$. The following
bound is for the two sets of rows taken together.

\begin{lemma}\label{lem:rank}
The initial rows are $p$-integral. If $b_c y_p\equiv a_c\pmod p$,
their rank modulo $p$ is at most $A+\lfloor p/\eta\rfloor+3$.
\end{lemma}
\begin{proof}
For a divisor $d$ prime to $p$, $d^{p-3}\equiv d^{-2}\pmod p$.
Since $L^{(p-3)/2}\equiv\sigma/L$, the positive coefficients of
$F_\pm$ below order $p$ agree with those of $J_k^{\pm\sigma}$
at the first cusp. The constant terms after multiplying by $b_c$
agree by hypothesis. At the second cusp use \eqref{eq:secondJ}
and \eqref{eq:localF}. An index $n$ in $F_{+,\gamma}$ occurs
after multiplication by $r^{1/2}G_\gamma^2$ at order $(n+3)/4$
in $Q$, and an index in $F_{-,\gamma}$ after the extra $H_\gamma$
at order $(n+1)/4$. The operators $\partial_z$ preserve the powers,
$W_\gamma,U_\gamma$ are regular, and the remaining normalized
multipliers have nonnegative orders. Thus only indices $n<p$ enter
the indicated rows. These observations also prove integrality
regardless of the congruence on the constant term.

We may now compute the indicated coefficients by substituting the
Eisenstein series. In both expansions $G^2 J_k^\sigma=G^p H^\delta
P_\sigma(t)$, with the analogous identity for $-\sigma$.
In characteristic $p$, $\tht(G^p)=0$, also for the fractional powers
at the second cusp. By \eqref{eq:tri} the first six functions, with
these substitutions, have the common description
\begin{equation}\label{eq:polyspace}
       G^p H^\delta(1-\kappa t)^{-2}\,
       \F_p[t]_{\le\lfloor p/\eta\rfloor+3}.
\end{equation}
Indeed differentiating $H^\delta$ introduces the factor
$-\delta\rho_0$. Each differentiation of a rational function of
$t$ increases the pole order at $1/\kappa$ by at most one and
preserves its growth bound at infinity. The term $\rho_0\tht V_0$
has at most a double pole after the powers of $H$ are removed.
The outer $H$ in the second triple introduces
$H^{2-2\delta}=(1-\kappa t)^{1-\delta}$ relative to the first,
adding at most one degree. Clearing the two denominator factors
adds at most two further degrees. In particular at level four the
denominator exponent is two and the degree bound is
$\lfloor p/4\rfloor+3$.

Multiplication of \eqref{eq:polforms} for $\mathcal H_p$ by $G$
gives $G\equiv G^p H^{\delta'}h_p(t)$ in every expansion used.
Differentiating once and applying the outer $H$ puts $HG,H\tht G$
in \eqref{eq:polyspace} as well, since $1+\delta'-\delta=2\delta'$.
Each polynomial here is identical in both expansions. In fact
\eqref{eq:polforms} is an identity of modular forms, and all the
ensuing operations use $\tht$ and rational functions of $t$ alone.
After multiplying by $P^{D_0}t^a$, the matrix is obtained by expanding
one polynomial per column, of degree at most $D_0+\lfloor p/\eta\rfloor+3$,
against common local factors and extracting the specified rows.
This linear map is defined also on Laurent expansions with negative
powers. One may extend the residue field to include $i$, since rank
does not change under scalar extension. The dimension of the
polynomial space proves the assertion.
\end{proof}

Let $N'=N+O(1)$ be large enough that all divisor indices in the
chosen rows are at most $4N'$. For the rest of this section assume
$p>\sqrt{4N'}$ and $p>3$. Write $M$ for the entire selected matrix
and $e_1,\ldots,e_N$ for its elementary-divisor exponents over
$\Z_{(p)}$. More explicitly, after clearing a common power of $p$,
choose an entry of least valuation as pivot and use integral row and
column operations to clear its column and row. The quotients used
are integral by the choice of pivot. Induction, absorption of units
and removal of the initial scaling give a diagonal matrix with entries
$p^{e_i}$ under invertible integral operations. In particular for
each integer $s$ the reductions of integral vectors $v$ admitting
a lift with $Mv\in p^s\Z_{(p)}^N$ form a space of dimension
$\#\{i:e_i\ge s\}$. This follows coordinate by coordinate on the
diagonal and holds for the transpose as well.

Every $e_i\ge-2$, since a divisor occurring in a primitive contains
at most one factor of $p$. Integrality of the $n_e$ initial rows
bounds each of $\#\{e_i<-1\}$ and $\#\{e_i<0\}$ by $\ell_p$.
For a stronger estimate differentiate the identity for $\mathcal H_p$
modulo $p$ on each expansion. Since $p-1\equiv-1$, this gives
\begin{equation}\label{eq:ratio}
 U\equiv\frac{\tht h_p}{h_p}-\delta'\rho_0
      =\frac{\mathfrak c}{\mathfrak b}\pmod p,\qquad
 \begin{aligned}
 \mathfrak b&=(1-\kappa t)^{\delta'}h_p,\\
 \mathfrak c&=(1-\kappa t)^{\delta'}\tht h_p
                 -\tfrac{\kappa}2\delta'th_p .
 \end{aligned}
\end{equation}
Choose lifts of degree at most
$b_p=\lfloor p/\eta\rfloor+\delta'$. We use the divisibility of
$\mathfrak b U-\mathfrak c$ coefficientwise by $p$, also as Laurent
series in $Q$ at level four. This uses no division by a series with
nonunit leading coefficient.

\begin{lemma}\label{lem:smith}
For $s=1,2$ put
\[
 D_s=6A-2(3-s)(A-sb_p)_+,\qquad h_p^*=(A-b_p)_+ .
\]
For every $c$ the exponents of $M$ satisfy
\begin{equation}\label{eq:negative}
 \#\{e_i<s-2\}\le\min(\ell_p,D_s),\qquad
 \#\{e_i\ge1\}\ge h_p^* .
\end{equation}
\end{lemma}
\begin{proof}
In either triple encode the column coefficients by
$S(t,Z)=\sum_{j=0}^2 S_j(t)Z^j$, $\deg S_j<A$. Apart from the
common factors, $G^2$ and the outer $H$ in the second triple, the
combination is
\begin{equation}\label{eq:S}
 S(t,U)F+\tfrac12 S_Z(t,U)W\partial F
                +\tfrac12 S_2(t)W^2\partial^2F ,
\end{equation}
where $F$ includes the multiplication by $b_c$ and $S_Z$ denotes
the derivative in $Z$. A coefficient of $\partial^v F$ for
$0\le v\le2$ has valuation at least $v-2$ in the range used. A
divisor divisible by $p$ occurs only at an index divisible by $p$,
and each differentiation contributes this index or half of it.
We can truncate the primitives first at $4N'$ since no later index
contributes, even at the second cusp, where $P_\gamma^{D_0}$ offsets
the poles of all $t_\gamma^a$, $a\le D_0$.

For $p^2M$ choose independently in each triple
\begin{equation}\label{eq:directions}
 S=(\mathfrak b Z-\mathfrak c)^s T,\qquad
       \deg_t T<A-sb_p,\qquad \deg_Z T\le2-s .
\end{equation}
A negative degree bound gives only the zero polynomial. In
\eqref{eq:S} the term involving $\partial^v F$ then gains at least
$v+(s-v)_+\ge s$ powers of $p$ after scaling, since the $v$th
derivative of $S$ in $Z$ removes at most $v$ of the displayed
factors. All other Laurent multipliers are $p$-integral.
Multiplication in \eqref{eq:directions} is injective modulo $p$
because $\mathfrak b$ is nonzero. We have
$(3-s)(A-sb_p)_+$ independent vectors per triple, and all $2A$
theta columns of $p^2 M$ are divisible by $p^2$. This proves the
first inequality by the diagonal criterion.

For the unscaled matrix the theta pair has the form $HG(1,U)$.
The choices $(-\mathfrak c T,\mathfrak b T)$, $\deg T<A-b_p$,
supported on this pair, have outputs in $p$ times the row lattice by
\eqref{eq:ratio}. They are independent on reduction, giving the
second inequality.
\end{proof}

At level four we can choose the lifts in \eqref{eq:ratio} so that
\begin{equation}\label{eq:lift}
       \mathfrak b U-\mathfrak c\equiv0\pmod{(p^2,q^p)}
\end{equation}
at the first cusp. Indeed \eqref{eq:pf} and \eqref{eq:conj} give
$\tht^2Y=64t(\tht+\nu)^2Y$ for $Y=G,G/H$ with
$\nu=1/4,3/4$, respectively. The conjugation identity uses only
$H^2=1-64t$, so holds on this expansion too. Comparing coefficients
and using $Y(0)=1$ gives
\[
 Y=\sum_{n\ge0}64^n\frac{(\nu)_n^2}{(n!)^2}t^n .
\]
Take $Y=G/H^{\delta'}$, and let $\widetilde h$ be this series
truncated through degree $m=\lfloor p/4\rfloor$. If $p=4m+1$ then
$\nu=1/4$, and if $p=4m+3$ then $\nu=3/4$. In both cases
$m+\nu=p/4$, so every coefficient from $m+1$ through $p-1$ is
divisible by $p^2$. Moreover $G^p\equiv1\pmod{(p,q^p)}$ implies
$Y\equiv h_p(t)$ in this quotient by \eqref{eq:polforms}. Both
polynomials have degree at most $m$ and $t=q+O(q^2)$, so
$\widetilde h\equiv h_p\pmod p$ coefficientwise. Replace $h_p$
in the two polynomials of \eqref{eq:ratio} by $\widetilde h$.
The identity $G\equiv H^{\delta'}\widetilde h\pmod{(p^2,q^p)}$
can be differentiated by $\tht=W\partial$, which preserves this
ideal. Taking logarithmic derivatives proves \eqref{eq:lift}, and
the congruence modulo $p$ at the other cusp is unchanged.

Complete the $h_p^*$ vectors of the last part of
Lemma~\ref{lem:smith} to a basis of the theta columns over
$\Z_{(p)}$, by extending their reductions to a basis and lifting
the extra vectors. Divide just the resulting $h_p^*$ output columns
by $p$ and denote the new matrix by $M'$. Its theta columns remain
integral on all rows, and those divided by $p$ vanish modulo $p$
on the initial rows at the first cusp by \eqref{eq:lift}. Thus
\[
 v_p(\Det)=h_p^*+v_p(\det M').
\]
Both negative-exponent bounds in \eqref{eq:negative} hold for $M'$,
since the two triples are unchanged. When $b_c y_p\equiv a_c$,
the initial rows at the first cusp in $M'$ still have rank at most
$A+\lfloor p/4\rfloor+3$ modulo $p$. The other theta columns are
integral combinations of the original pair with its polynomial
multiples. This gives a positive contribution from these rows in
addition to the extracted factors.

For $x\ge0$ set $a=1/8$ and define
\begin{equation}\label{eq:weights}
 \begin{aligned}
 e(x)&=\begin{cases}
 \min(1-\rho,x)+\min(\rho,x/4)&(L=4),\\
 \min(1,x)&(L=3),
 \end{cases}& l(x)&=1-e(x),\\
 k(x)&=(e(x)-a-x/\eta)_+,& h_1(x)&=(a-x/\eta)_+,\\
 d_s(x)&=6a-2(3-s)(a-sx/\eta)_+ \quad(s=1,2).&&
 \end{aligned}
\end{equation}
With the argument $x$ suppressed put
\begin{equation}\label{eq:Kg}
 \begin{aligned}
 K&=\begin{cases}
  \max\{k,h_1+(\min(1-\rho,x)-a-x/4)_+\}&(L=4),\\
  \max\{k,h_1\}&(L=3),
 \end{cases}\\
 J&=K-\min(l,d_1)-\min(l,d_2)
   =K-2l+(l-d_1)_++(l-d_2)_+,\\
 g&=\min\{K-h_1,(d_1-l)_+\}.
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:lower}
For $p>\sqrt{4N'}$, $p>3$, and $x=p/N$ we have uniformly
\begin{equation}\label{eq:lower}
 v_p(\Det)\ge N\big(J(x)-\mathbf1_{b_c y_p\not\equiv a_c\bmod p}
                                    g(x)\big)-O(1).
\end{equation}
\end{proposition}
\begin{proof}
By \eqref{eq:split}, $n_e=Ne(x)+O(1)$ and $\ell_p=Nl(x)+O(1)$.
Also $D_s=Nd_s(x)+O(1)$ and $h_p^*=Nh_1(x)+O(1)$. For any of our
matrices the sum of its exponents is at least
\[
 \#\{e_i\ge1\}-\#\{e_i<0\}-\#\{e_i<-1\}.
\]
If $b_c y_p\equiv a_c$, Lemma~\ref{lem:rank} gives at least
$Nk-O(1)$ independent combinations of initial rows divisible by
$p$ on every column. The diagonal criterion for the transpose and
Lemma~\ref{lem:smith} give the maximum of $Nk$ and $Nh_1$ up to a
bounded error. At level four applying the row argument to $M'$ at
the first cusp instead gives
$N(\min(1-\rho,x)-a-x/4)_+-O(1)$ positive exponents. Restoring
$h_p^*$ gives the second expression in the maximum defining $K$.
The two negative terms are bounded in both matrices by
$\min(\ell_p,D_s)$ for $s=2,1$ respectively. This proves the bound
$NJ-O(1)$ in this case.

For arbitrary $c$, \eqref{eq:negative} already gives
$N(J-K+h_1)-O(1)$. To obtain the other estimate in the minimum
defining $g$, consider either $M$ with all initial rows or $M'$ with
the initial rows of the first cusp. Call the matrix $M_*$ and the
number of rows under consideration $n_*$. Write
\[
 B_*=p^2 M_*\bmod p,\qquad r_2=\rank B_*=\#\{e_i=-2\}
                                  \le\min(\ell_p,D_1)
\]
for its own elementary divisors. Let $V$ be the subspace over $\F_p$
formed by all the theta directions and the two spaces in
\eqref{eq:directions} at $s=1$. It has codimension $D_1$ and
$V\subset\ker B_*$.

On $V$ the selected initial rows have rank at most
$A+\lfloor p/\eta\rfloor+3$. To see this choose an integer $c'$ lifting
$y_p$. Compare the columns with those for $c'$ on the same rows,
multiplying the two triples for $c'$ by $b_c$. Before reduction the
only change in \eqref{eq:S} at the first cusp is a multiple of
$\omega(a_c-b_c c')S(t,U)$. This vanishes modulo $p$ on $V$ by
\eqref{eq:ratio}. At the second cusp the two expressions agree
identically. The theta operations are independent of $c$.
Lemma~\ref{lem:rank} and the first-cusp bound for $M'$ therefore apply
on $V$, even when $p\mid b_c$, as multiplying columns by $b_c$
cannot increase the rank after reduction.

On the full kernel of $B_*$ the rank increases by at most $D_1-r_2$.
An integral combination of the $n_*$ rows annihilating this kernel
modulo $p$ reduces into the row space of $B_*$. Subtract a lift of
that row combination of $p^2 M_*$ to make the output divisible by
$p$ on every column. This changes the original coefficients by
multiples of $p^2$, so independent reductions remain independent.
We have proved
\[
 \#\{e_i\ge1\}\ge (n_*-A-p/\eta)_+-(D_1-r_2)-O(1).
\]
The two negative contributions together are at most
$r_2+\min(\ell_p,D_2)$. Cancelling $r_2$ leaves $D_1$ in place of
$\min(\ell_p,D_1)$, a decrease of $(D_1-\ell_p)_+$ in the lower
bound. Restore the extracted factors when using $M'$ and take the
larger estimate. This gives $N(J-(d_1-l)_+)-O(1)$, which together
with the bound from the theta columns proves \eqref{eq:lower}.
\end{proof}

We give the calculations for \eqref{eq:weights}--\eqref{eq:Kg} at
the proportions in \eqref{eq:split}. In the following lists functions
are linear between successive vertices and zero to the right of the
last vertex. The function $g$ is also zero to the left of its first
vertex. At level four the vertices are
\begin{equation}\label{eq:verts4}
 \begin{aligned}
 K:\quad &(0,\tfrac18),\ (\tfrac16,\tfrac1{12}),\
  (\tfrac14,\tfrac18),\ (\tfrac{37}{50},\tfrac{123}{200}),\
  (\tfrac{26}{25},\tfrac{123}{200}),\ (\tfrac72,0),\\
 g:\quad &(\tfrac13,0),\ (\tfrac12,\tfrac38),\
  (\tfrac{37}{50},\tfrac{123}{200}),\
  (\tfrac{26}{25},\tfrac{123}{200}),\ (\tfrac72,0).
 \end{aligned}
\end{equation}
Indeed up to $1-\rho$ one has $e=5x/4$. The extra term added
to $h_1$ begins at $1/6$ and their sum meets $k$ at $1/4$.
Between $1-\rho$ and $4\rho$ the contribution $x/4$ to $e$
cancels the degree term in $k$. The positive part of $d_1-l$
starts at $1/3$ with slope $9/4$ and meets $K-h_1$ at $1/2$.
At level three $k$ starts at $3/20$ and overtakes $h_1$ at $1/4$,
while $d_1-l$ becomes positive at $9/20$ with slope $5/3$ and
meets $K-h_1$ at $3/4$. This gives
\begin{equation}\label{eq:verts3}
 \begin{aligned}
 K:\quad &(0,\tfrac18),\ (\tfrac14,\tfrac1{12}),\
              (1,\tfrac{17}{24}),\ (\tfrac{21}4,0),\\
 g:\quad &(\tfrac9{20},0),\ (\tfrac34,\tfrac12),\
              (1,\tfrac{17}{24}),\ (\tfrac{21}4,0).
 \end{aligned}
\end{equation}
For the two corrections $(l-d_s)_+$ the triangles have initial
heights $3/4,1/2$ and common descending slope of magnitude $9/4$
at level four and $5/3$ at level three. Also $\int 2l$ is
$(1-\rho)^2+4\rho^2$ at level four and one at level three.
Integrating the linear pieces on $[0,\infty)$ gives
\begin{equation}\label{eq:areas}
 \setlength{\arraycolsep}{3.4pt}
 \begin{array}{c|ccccc|cc}
 L &\int K&\int 2l&\int(l-d_1)_+&\int(l-d_2)_+&\int J&
       g_*=\max g&\int g\\ \hline
 4&27559/24000&409/500&1/8&1/18&36781/72000&123/200&1091/1000\\
 3&117/64&1&27/160&3/40&343/320&17/24&277/160
 \end{array}
\end{equation}
The effect of the choice of cusp lengths can be seen by varying
$\rho$ between $1/5$ and $13/50$. The change in $e$ is confined
to $[1-\rho,4\rho]$, where $K=k$ and both corrections vanish.
Thus the decrease in $\int J$ from its value at $1/5$ is three
times the increase of $\int l$, namely
$\tfrac{15}{2}(\rho-1/5)^2$. This accounts for the change in the
finite-prime estimate when using more coefficients at $1/2$ to
increase the divisibility in Proposition~\ref{prop:two}.

\section{Prime densities, intervals and heights}\label{sec:density}

We now compare the two estimates for $\Det$. It is useful to retain
the homogeneous congruence $b_c y_p\equiv a_c$ until the final
counting step. This allows the height to be of the same order as the
upper endpoint of the interval.

We include the analytic details of the prime number theorem in the
form needed here. Write $\vartheta(x)=\sum_{p\le x}\log p$. Then
\begin{equation}\label{eq:pnt}
 \vartheta(x)\sim x,\qquad \pi(x)\sim x/\log x,\qquad
 \sum_p f(p/T)\log p=T\int_0^\infty f(v)\,dv+o(T)
\end{equation}
for every bounded, compactly supported, piecewise continuous $f$
with finitely many pieces.

To see this, the divisibility of $\binom{2n}n$ by the primes in
$(n,2n]$ gives $\vartheta(2n)-\vartheta(n)\le2n\log2$.
Summing at powers of two shows $\vartheta(x)=O(x)$. For
$\Re s>1$ unique factorization and absolute convergence give
$\zeta(s)=\prod_p(1-p^{-s})^{-1}$ and
\[
 -\frac{\zeta'}{\zeta}(s)
  =\Phi(s)+\sum_p\sum_{j\ge2}\frac{\log p}{p^{js}},
 \qquad
 \Phi(s)=\sum_p\frac{\log p}{p^s}
         =s\int_1^\infty\vartheta(x)x^{-s-1}\,dx .
\]
The double sum is holomorphic for $\Re s>1/2$ by locally uniform
convergence. Integrating $\lfloor x\rfloor$ in the same way gives
$\zeta(s)=s/(s-1)-s\int_1^\infty\{x\}x^{-s-1}\,dx$ for $\Re s>0$
by continuation. For real $\sigma>1,t\ne0$ the logarithm of
$\zeta(\sigma)^3|\zeta(\sigma+it)|^4|\zeta(\sigma+2it)|$ is
nonnegative, on expanding the Euler product and using
$3+4\cos u+\cos(2u)=2(1+\cos u)^2$. A zero at $1+it$ would make
the product tend to zero as $\sigma\downarrow1$, a contradiction.
Thus $\Phi(s)-1/(s-1)$ extends holomorphically across the line
$\Re s=1$.

We give the contour argument for the passage to the asymptotic.
If a bounded piecewise continuous function $f_0$ on $[0,\infty)$
has Laplace transform $F(z)$ extending holomorphically to a
neighbourhood of $\Re z\ge0$, then $\int_0^T f_0(t)\,dt\to F(0)$.
Indeed set $F_T(z)=\int_0^T f_0(t)e^{-zt}\,dt$. For fixed $R>0$
apply the residue formula to $F_T$ on $|z|=R$ and to $F$ on the
right semicircle closed by a path just to the left of the imaginary
axis within the domain of continuation. Use in both cases the kernel
$e^{Tz}(1+z^2/R^2)/z$. On the right semicircle
$|e^{Tz}(F_T-F)|\le\|f_0\|_\infty/\Re z$ and on the left semicircle
$|e^{Tz}F_T|\le\|f_0\|_\infty/|\Re z|$. As
$|1+z^2/R^2|=2|\Re z|/R$ on the circle, the two contributions to
the difference are at most $2\|f_0\|_\infty/R$ in total. The integral
of $F$ on the fixed left path tends to zero by dominated convergence,
the endpoints having length measure zero. Letting $R\to\infty$
proves the assertion.

Apply it to $f_0(t)=e^{-t}\vartheta(e^t)-1$, with transform
$\Phi(1+z)/(1+z)-1/z$. We obtain convergence of
$\int_1^\infty(\vartheta(x)-x)x^{-2}\,dx$. For $\lambda>1$,
integration over $[x,\lambda x]$ and $[x/\lambda,x]$ and monotonicity
of $\vartheta$ give
\[
 \frac{\log\lambda}{\lambda-1}
 \le\liminf\frac{\vartheta(x)}x
 \le\limsup\frac{\vartheta(x)}x
 \le\frac{\log\lambda}{1-1/\lambda}.
\]
Let $\lambda\downarrow1$. Partial summation gives
$\pi(x)=\vartheta(x)/\log x+
\int_2^x\vartheta(t)/(t\log^2t)\,dt$, with the integral
$O(x/\log^2x)$ by splitting at $\sqrt x$. Approximation by step
functions gives the last assertion of \eqref{eq:pnt}.

For any subset $\mathcal S$ of primes up to $X$, even one depending
on $X$, we consequently have
\begin{equation}\label{eq:uniform}
 0\le\#\mathcal S\log X-\sum_{p\in\mathcal S}\log p
 \le\pi(X)\log X-\vartheta(X)=o(X).
\end{equation}
In particular the number of distinct primes up to $X$ dividing an
integer $b\ge1$ with $\log b=O(X)$ is at most
$(X^{-1}\log b+o(1))\pi(X)$, uniformly for a fixed implied constant.

For $L=4,3$ respectively, let $g$ be given by \eqref{eq:verts4},
\eqref{eq:verts3}, and write
\begin{equation}\label{eq:H}
 H_0=\int_0^\infty J(x)\,dx-C_L^*
     =\begin{cases}
        34433/360000 &(L=4),\\
        2247/8000 &(L=3).
       \end{cases}
\end{equation}

\begin{proposition}\label{prop:comparison}
For $T\to\infty$ and $c=a_c/b_c$ in lowest terms with $b_c>0$ and
$h(c)=O(T)$ one has, uniformly,
\begin{equation}\label{eq:comparison}
 \sum_{\substack{p\ge5\\ b_c y_p\not\equiv a_c\bmod p}}
           g(p/T)\log p
 \ge H_0 T-\tfrac34 h(c)-o(T).
\end{equation}
\end{proposition}
\begin{proof}
Choose $N=T+O(1)$ divisible by $24$ at level four or by $8$ at
level three. For the selected nonzero rational determinant we have
$\log|\Det|=\sum_p v_p(\Det)\log p$ by factoring numerator and
denominator. For $p\le\sqrt{4N'}$ outside $\mathcal B_L$, the lower
bound for the valuation of each entry is
$-O(1)-2\lfloor\log(4N')/\log p\rfloor$ by the description of
\eqref{eq:matrix}. These primes together contribute at worst
$-O(N^{3/2}\log(2N))$ to the sum for the determinant. At primes
above $4N'$ all entries are integral. Sum \eqref{eq:lower} over
$\sqrt{4N'}<p\le6N$, using integrality beyond $4N'$ for large $N$.
Both $J$ and $g$ vanish beyond $21/4$, and \eqref{eq:pnt} bounds the
sum of the $O(1)$ errors times $\log p$ by $O(N)$. Extending the
bounded weights over the small primes introduces $o(N^2)$ in the
determinant estimate. It follows that
\[
 \begin{aligned}
 \log|\Det|-\sum_{p\in\mathcal B_L}v_p(\Det)\log p
 \ge N^2\int_0^\infty J(x)\,dx
 -N\sum_{\substack{p\ge5\\ b_c y_p\not\equiv a_c\bmod p}}
                          g(p/N)\log p-o(N^2).
 \end{aligned}
\]
Compare with \eqref{eq:upper} and divide by $N$. As $g$ is Lipschitz
with bounded support, replacement of $N$ by $T$ in the sum changes
it by $O(1)$ by \eqref{eq:pnt}. This proves \eqref{eq:comparison}.
The prime sum includes every $p\ge5$ dividing $b_c$, with its indicated
weight, by coprimality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
Let $[s,R]$ be the support of $g$ and $g_*=\max g$. Choose $b,u_0$
as follows. In the last column $\lambda$ is the absolute slope on
the final segment.
\begin{equation}\label{eq:scales}
 \begin{array}{c|ccccc}
 L&s&R&b&u_0&\lambda\\ \hline
 4&1/3&7/2&127/25&27/8&1/4\\
 3&9/20&21/4&16/3&121/25&1/6
 \end{array}
\end{equation}
For all $x>0$ we have
\begin{equation}\label{eq:overlap}
             \sum_{m\ge0}g(b^m x)\le g_* .
\end{equation}
Indeed $b^2s>R$, so at most two consecutive terms are nonzero.
On their overlap write the sum as $g(y)+g(by)$,
$s\le y\le R/b$. At level four $by>26/25$ and $R/b<37/50$.
The sum has slopes $9/4-b/4$ and $1-b/4$ on the two sides of
$1/2$, where its value is $3/8+(7/2-b/2)/4=123/200$.
At level three $by>1$ and $R/b<1$. The slopes are $5/3-b/6$
and $5/6-b/6$ on the two sides of $3/4$, where its value is
$1/2+(21/4-3b/4)/6=17/24$. This proves \eqref{eq:overlap}.
These choices of $b$ come from requiring equality at the respective
vertices $1/2$ and $3/4$. In particular, at level four the maximum
of $g$ is $7/8-\rho$, while the sum at $1/2$ is $5/4-b/8$.
Equating them gives $b=3+8\rho$.

Use \eqref{eq:comparison} with $c=c_X$ and
$T_m=X/(u_0 b^m)$ for $0\le m<M$, with $M$ fixed. The sum of
the height terms is $o(X)$ by hypothesis. Since $bu_0>R$, only
$m=0$ uses primes above $X$. Their contribution is bounded by
\[
 \frac X{u_0}\int_{u_0}^\infty g(x)\,dx+o(X)
     =\frac X{u_0}\frac{\lambda}2(R-u_0)^2+o(X)
\]
by \eqref{eq:pnt}. Up to $X$ the contribution per prime is at most
$g_*\log X$ by \eqref{eq:overlap}. The primes dividing $b_{c_X}$
are $o(\pi(X))$ by \eqref{eq:uniform}. Divide by $g_*\pi(X)\log X$,
let $X$ tend to infinity and then let $M$ tend to infinity. The
resulting lower limit is at least
\begin{equation}\label{eq:natural}
 \frac{H_0 b/(b-1)-\lambda(R-u_0)^2/2}{u_0g_*}
 =\begin{cases}
 17205089/304867800 &(L=4),\\
 517427/5348200 &(L=3).
 \end{cases}
\end{equation}

The values of $u_0$ in \eqref{eq:scales} are convenient rational
approximations to the stationary point of the expression in
\eqref{eq:natural} on the final linear segment. Indeed its derivative
has the sign of $\lambda(R^2-u_0^2)/2-H_0b/(b-1)$.

For fixed $c$ integrate \eqref{eq:comparison} against $dT/T^2$
from a sufficiently large constant to $X$. The lower bound is
$H_0\log X-o(\log X)$, since the constant height contributes $O(1)$
and the integral of $o(T)/T^2$ is $o(\log X)$ by splitting at any
sufficiently large fixed point. Substitution of $x=p/T$ bounds the
contribution of each prime by $(\int g)(\log p)/p$, and only primes
$p\le RX$ occur. Removing the finitely many primes of the denominator
and replacing $X$ by $X/R$ gives the required lower bound for the
weight $(\log p)/p$, namely
\[
       \frac{H_0}{\int g}=
       \begin{cases}34433/392760 &(L=4),\\2247/13850 &(L=3).\end{cases}
\]
If $A(t)$ denotes the sum with that weight over the prescribed primes
up to $t$, the reciprocal-prime sum equals
$A(X)/\log X+\int_2^X A(t)/(t\log^2t)\,dt$ by partial summation.
Insert $A(t)\ge(H_0/\int g-\varepsilon)\log t$ for sufficiently
large $t$ and let $\varepsilon\downarrow0$ to obtain the same lower
bound after division by $\log\log X$.
\end{proof}

The restriction to fixed $c$ in the last assertion is necessary
for the height range considered here. Given arbitrary residues
$y_p$, take $Y=X/(\log X)^2$ and choose an integer $0\le c_X<
\prod_{5\le p\le Y}p$ with all prescribed residues up to $Y$.
Such an integer is obtained by adding the residues times the products
of the other primes, each product multiplied by its inverse at the
omitted prime, and reducing modulo the full product. Then
$h(c_X)\le Y\log Y=o(X)$. Partial summation of \eqref{eq:pnt} gives
$\sum_{p\le x}(\log p)/p\sim\log x$ and
$\sum_{p\le x}1/p\sim\log\log x$. Both tails from $Y$ to $X$ are
negligible after their respective normalizations.

To prove Corollary~\ref{cor:applications}, for $0\le\alpha<1$ and $u>0$ put
\[
 I(\alpha,u)=
 \frac{H_0-\int_0^{\alpha u}g(x)\,dx-\int_u^\infty g(x)\,dx}{u g_*}.
\]
Use $T=X/u$ in \eqref{eq:comparison} and subtract the two exterior
intervals by \eqref{eq:pnt}. The remaining sum is at most $g_*\log X$
times the number of primes in question. Thus for $c_X=a_X/b_X$,
$h_X=h(c_X)=O(X)$, we have
\begin{equation}\label{eq:interval}
 \frac{\#\{5\le p\le X:\ p>\alpha X,\ b_Xy_p\not\equiv a_X\pmod p\}}
      {\pi(X)}
 \ge I(\alpha,u)-\frac{3h_X}{4g_*X}-o(1).
\end{equation}
Requiring $p\nmid b_X$ further subtracts at most
$(\log b_X)/X+o(1)$ by \eqref{eq:uniform}. The following values
follow by integrating the segments in \eqref{eq:verts4} and
\eqref{eq:verts3}. In particular the right integral is
$\lambda(R-u)^2/2$ in each row.
\[
 \begin{array}{c|cc|ccc}
 L&\alpha&u&\int_0^{\alpha u}g&\int_u^\infty g&I(\alpha,u)\\ \hline
 4&0&27/8&0&1/512&269839/5977800\\
 4&1/6&13/4&55/1152&1/128&4811/239850\\
 3&0&121/25&0&1681/120000&4003/51425\\
 3&1/5&9/2&51/320&3/64&199/8500
 \end{array}
\]

\begin{proof}[Proof of Corollary~\ref{cor:applications}]
By Corollary~\ref{cor:sun} a single nonvanishing condition suffices
for every $r$ and every $n$. For $p>5$ the identity
$\delta_{6,p}=(25/9)\delta_{2,p}$ identifies the two conditions,
and $\delta_{3,p}=-6D_p$ gives the other set. Apply
Theorem~\ref{thm:density} at $c=0$. At a prime of definition of $c_X$
the shifted difference has valuation $2r$ for all $r$ precisely if
$\delta_{d,p}\ne c_X$ modulo $p$. This compares $E_{p-3},D_p,E_{p-3}$
with $-c_X,-c_X/6,-9c_X/25$ for $d=2,3,6$, respectively. Multiplication
by a fixed nonzero rational changes logarithmic height by $O(1)$,
by applying the numerator and denominator bound in both directions.
It changes the eligible primes only among the prime divisors of
that scalar's numerator and denominator. Pairing $c_X$ and
$25c_X/9$ gives a common condition for $d=2,6$ away from $5$.

The rows of the table with $\alpha>0$ prove the interval bounds by
\eqref{eq:interval} for $h_X=o(X)$, with the same specializations
at zero for the exact valuations. Finally, if every prescribed
congruence holds, the numerator in \eqref{eq:interval} with
$\alpha=0$ is zero. For $h_X\le X$ we obtain
$h_X/X\ge 4g_* I(0,u)/3-o(1)$. In the first and third rows the
constants are $269839/7290000$ and $4003/54450$, respectively.
They are less than one, so the same conclusion holds when $h_X>X$.
\end{proof}

\section*{Acknowledgements}
The author used Codex 6.3 Astra and Gemini Neon to assist with the
research, to search for related literature, to check the correctness of
the proofs and to polish and revise the exposition of the manuscript.

\clearpage
\pdfbookmark[1]{References}{bib}
\bibliographystyle{amsplain}
\bibliography{references}
\bigskip
\noindent\textsc{Junrong Luo}\\
School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China\\
\textit{E-mail address}\quad\href{mailto:junrong_luo@whu.edu.cn}{\texttt{junrong\_luo@whu.edu.cn}}
\end{document}